\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\input{glyphtounicode}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\nc}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\ac}{\sim_{\mathrm{AC}}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\diff}{\mathrm{diff}}
\newcommand{\topcat}{\mathrm{top}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calS}{\mathcal{S}}

\begin{document}

\title[Paired fillings of free-by-cyclic groups]{Paired fillings of hyperbolic free-by-cyclic groups}
\author{Fereydoun Memarzanjany}
\subjclass[2020]{Primary 20F05, 57K40; Secondary 20F67, 57K45, 20F10}
\keywords{Free-by-cyclic groups, normal generation, Andrews--Curtis moves, word-hyperbolic groups, ribbon disks, four-dimensional open books, undecidability}
\date{2 January 2027}

\begin{abstract}
Fix an integer $n\ge 3$. From any unimodular two-generator, two-relator
presentation $P$ we construct a three-generator, two-relator presentation $Q$
of a torsion-free word-hyperbolic group $F_n\rtimes\mathbb{Z}$. Two height-one
sections $m$ and $\mu$ differ by a primitive fibre generator. The monodromy
is fully irreducible and atoroidal with homology polynomial $t^n-t-1$.
We can fix its action on any preselected lower central quotient across all
inputs and compute faithful integral matrix representations. The $\mu$-filling
is ordinarily Andrews--Curtis trivial, and $\mu$ is a meridian of an
aspherical smooth ribbon disk exterior in the standard ball. The $m$-filling
recovers $P$ up to ordinary moves and one isolated pair. Separate section
surgeries give the standard four-sphere and the boundary of a five-dimensional
thickening of $P$. Assuming two-relator triviality is undecidable, we deduce
undecidability of normal generation and topological sphere recognition
in these families.
\end{abstract}

\maketitle
\raggedbottom

\section{Introduction}\label{sec:intro}

Let $G$ be a finitely presented group admitting an epimorphism $\chi\colon G\to\Z$.
A splitting of $\chi$ is determined by the image $z\in\chi^{-1}(1)$ of $1\in\Z$,
which we call a \emph{height-one section}. For any $z\in G$, write
$G(z)=G/\nc{z}_G$ for the corresponding single-relator \emph{filling} of $G$,
where $\nc{z}_G$ denotes the normal closure of $z$ in $G$, and call $z$ a
\emph{normal generator} (or \emph{killer}) of $G$ if $G(z)=1$. Suppose that
$G=F_n\rtimes_\phi\Z$ is a hyperbolic free-by-cyclic group, $\mu\in\chi^{-1}(1)$
is a certified ribbon meridian whose filled presentation admits an explicit
Andrews--Curtis trivialization, and $m\in\chi^{-1}(1)$ differs from $\mu$ by a
single primitive generator of the free fibre $F_n$. Two natural questions arise.
First, how difficult can it be to decide whether the neighbouring section $m$
normally generates $G$? Second, even when both $\mu$ and $m$ normally generate
$G$, does the explicit Andrews--Curtis trivialization of the $\mu$-filling force
an ordinary or stable trivialization of the $m$-filling?

To state our conventions precisely, we fix the standard operations of
Andrews and Curtis~\cite[pp.~192--193]{AC1965} on ordered tuples of relators.

\begin{definition}[Presentations and Andrews--Curtis moves]\label{def:ac}
Let $F=F(z_1,\ldots,z_r)$ be the free group on an ordered basis
$(z_1,\ldots,z_r)$.
\begin{enumerate}
\item\label{itm:ac-ord} An \emph{elementary ordinary Andrews--Curtis move} on an
ordered $k$-tuple of relators $(r_1,\ldots,r_k)\in F^k$ transforms a single
entry $r_i$, followed by free reduction in $F$, in one of three ways:
\begin{enumerate}
\item[\textup{(a)}] inversion $r_i\mapsto r_i^{-1}$;
\item[\textup{(b)}] conjugation $r_i\mapsto g r_i g^{-1}$ by a word $g\in F$
(which factors into single-letter conjugations);
\item[\textup{(c)}] right multiplication $r_i\mapsto r_i r_j$ by a distinct
entry $r_j$ ($j\ne i$).
\end{enumerate}
We write $(r_1,\ldots,r_k)\ac(s_1,\ldots,s_k)$ in $F$ if the second tuple is
obtained from the first by a finite sequence of elementary ordinary moves.
Left multiplication $r_i\mapsto r_j r_i$ (via inverting $r_i$ and $r_j$,
right-multiplying $r_i^{-1}\mapsto r_i^{-1}r_j^{-1}$, and restoring signs),
multiplication by a signed conjugate $g r_j^{\pm 1} g^{-1}$ (by temporarily
inverting and conjugating row $j$, multiplying, and restoring row $j$), and row
transpositions $(a,b)\mapsto(ab,b)\mapsto(ab,a)\mapsto(b,a)$ (where the second
step multiplies $b$ on the right by $(ab)^{-1}$ and inverts, and the third
multiplies $ab$ on the left by $a^{-1}$) are all derived ordinary moves.
An ordered $r$-tuple in $F(z_1,\ldots,z_r)$ is \emph{ordinarily
Andrews--Curtis trivial} if it is $\ac$-equivalent to $(z_1,\ldots,z_r)$.
\item\label{itm:ac-stab} \emph{Stable Andrews--Curtis equivalence} is
the equivalence relation generated by adjoining to ordinary moves the addition
and deletion of an isolated generator--relator pair, passing between
$(r_1,\ldots,r_k)$ in $F(z_1,\ldots,z_r)$ and $(r_1,\ldots,r_k,t)$ in
$F(z_1,\ldots,z_r,t)$ where $t$ does not occur in $r_1,\ldots,r_k$.
\item\label{itm:ac-unimod} A balanced two-generator presentation
$P=\langle x,y\mid p,q\rangle$ is \emph{unimodular} if the exponent vectors of
$p$ and $q$ in $F(x,y)_{\ab}\cong\Z^2$ form a $\Z$-basis (determinant $\pm 1$).
We write $G(P)=F(x,y)/\nc{p,q}_{F(x,y)}$ for the group presented by $P$.
\end{enumerate}
\end{definition}

Throughout the paper, $[g,h]=g h g^{-1} h^{-1}$ and $\Inn(g)(u)=g u g^{-1}$.
The lower central series of a group $\Lambda$ is defined by $\gamma_1\Lambda=\Lambda$
and $\gamma_{j+1}\Lambda=[\gamma_j\Lambda,\Lambda]$ for $j\ge 1$. A \emph{marked
group} $(G,\mu)$ consists of a group $G$ together with a distinguished element
$\mu\in G$; for the exterior $E=B^4\setminus\nu(D)$ of a smoothly embedded
oriented $2$-disk $(D,\partial D)\subset(B^4,S^3)$ (or the exterior of an
oriented $2$-sphere in a $4$-manifold), $(G,\mu)$ means an isomorphism
$\pi_1(E)\xrightarrow{\sim} G$ sending a positive based meridian of $D$ (or of
the $2$-sphere) to $\mu$.

Our main unconditional result embeds arbitrary unimodular rank-two presentations
into paired height-one fillings of torsion-free word-hyperbolic free-by-cyclic
groups of every prescribed fibre rank $n\ge 3$.

\begin{theorem}[Paired fillings in every fibre rank $n\ge 3$]\label{thm:main}
Fix an integer $n\ge 3$. There is an effective algorithm taking any unimodular
presentation $P=\langle x,y\mid p,q\rangle$ to a three-generator, two-relator
presentation
\begin{equation}\label{eq:Q-pres}
Q=\langle x,y,m\mid U,V\rangle,\qquad \mu=m x^{-1},
\end{equation}
such that the following properties hold simultaneously:
\begin{enumerate}
\item\label{itm:main-hyp} The group $G=G(Q)$ splits as a free-by-cyclic
semidirect product $F_n\rtimes_\phi\langle m\rangle$ with $m w m^{-1}=\phi(w)$
($w\in F_n$), where $x,y$ belong to an explicit free basis of the kernel
$F_n=\ker(G\to G_{\ab}\cong\Z)$. The group $G$ is torsion-free and
word-hyperbolic, the outer class $[\phi]\in\Out(F_n)$ is fully irreducible and
atoroidal, and in the specified basis ordering the induced homology matrix
$\phi_*\in\GL_n(\Z)$ is the companion matrix of $t^n-t-1$.
\item\label{itm:main-paths} The algorithm produces explicit ordinary
Andrews--Curtis paths in $F(x,y,m)$:
\begin{equation}\label{eq:main-paths}
(U,V,m)\ac(p,q,m),\qquad (U,V,\mu)\ac(x,y,m).
\end{equation}
Moreover, substituting $m=1$ in $(U,V)$ yields a pair $\ac$-equivalent to
$(p,q)$ in $F(x,y)$, whereas substituting $m=x$ yields a pair $\ac$-equivalent
to $(x,y)$ in $F(x,y)$. Consequently $G(m)\cong G(P)$ and $G(\mu)=1$, so $m$
normally generates $G$ if and only if $G(P)=1$.
\item\label{itm:main-ribbon} There exists a smooth ribbon disk $D\subset B^4$
in the standard $4$-ball whose exterior $B^4\setminus\nu(D)$ is aspherical and
has marked group $(G,\mu)$.
\item\label{itm:main-nilp-lin} If an integer $j\ge 2$ is chosen in advance, the
algorithm can be arranged so that $\phi$ induces one fixed reference
automorphism on $F_n/\gamma_j F_n$ independent of $P$. Furthermore, from $P$
one can effectively compute a faithful integral representation
$G\hookrightarrow\SL_d(\Z)$ in a dimension $d$ allowed to depend on $P$.
\end{enumerate}
\end{theorem}

\begin{remark}[Sharpness of rank three and relation between the two sections]\label{rem:rank-three-sharp}
Fibre rank $n=3$ is the smallest nonabelian free fibre rank for which
Theorem~\ref{thm:main}\eqref{itm:main-hyp} can hold: every automorphism of
$F_2=F(z_1,z_2)$ sends $[z_1,z_2]$ to a conjugate of $[z_1,z_2]^{\pm 1}$, as is
immediate on Nielsen generators, so no outer automorphism of $F_2$ is atoroidal
and every $F_2\rtimes\Z$ contains $\Z^2$. Within each group $G$ produced by
Theorem~\ref{thm:main}, both $m$ and $\mu=m x^{-1}=\phi(x)^{-1}m$ map to $+1$
under $G\to G_{\ab}\cong\Z$ and induce the same outer class
$[\phi]\in\Out(F_n)$; their actions on $F_n$ by conjugation differ only by the
inner automorphism $\Inn(\phi(x)^{-1})$. Across varying inputs the ambient
group $G$, the relators $U,V$, and the full outer class $[\phi]$ are allowed
to vary. The homology matrix and any preselected action on $F_n/\gamma_j F_n$
remain fixed for the corresponding choice of algorithm.
\end{remark}

We keep two distinct routes to the interpolating relator $T$ underlying $Q$
explicit in Section~\ref{sec:construction}. The first route
(Section~\ref{subsec:route-lift}, Lemma~\ref{lem:lift}) lifts simultaneously
into $\nc{D}\cap\gamma_j F(x,y)$ at any prescribed lower-central depth $j\ge 2$
by terminating free-group witness enumeration, and also handles an arbitrary
finite-index normal subgroup $N\lhd F(x,y)$ for Theorem~\ref{thm:trans}. The
second route (Section~\ref{subsec:route-direct},
Proposition~\ref{prop:direct-route}) applies at $j=2$ when only the companion
homology matrix is required: it factors commutator discrepancies directly by
adjacent letter swaps after a preliminary conjugation that zeroes the signed
commutator count, avoiding witness enumeration altogether.

Sections~\ref{sec:construction}--\ref{sec:geometry} are unconditional.
Section~\ref{sec:kernel} constructs the free-by-cyclic group $G$, verifies both
filling reductions, and exhibits positive and negative examples
(Examples~\ref{ex:basis-n3} and~\ref{ex:negative}). Section~\ref{sec:hyperbolic}
proves full irreducibility, atoroidality, word-hyperbolicity, and effective
$\SL_d(\Z)$-linearity. Section~\ref{sec:geometry} establishes the marked smooth
ribbon disk realization, transports the paired test to a specified
deficiency-one Wirtinger star (Corollary~\ref{cor:star}, compared with
Yoshikawa~\cite{Yos1982} and Hillman~\cite{Hil2018}), and constructs paired
framed surgeries $(X_m,X_\mu)$ on an oriented $\#^n(S^1\times S^2)$-bundle over
$S^1$ producing smooth open books with $X_\mu\cong_{\diff} S^4$ and
$X_m\cong_{\diff}\partial W(P)$ (Proposition~\ref{prop:geom} and
Lemma~\ref{lem:thick}).

Section~\ref{sec:decision} isolates the exact external undecidability inputs.
Conditional on Theorem~B of MacManus and Vankov~\cite{MV2026},
Corollary~\ref{cor:conditional} proves undecidability of normal generation by
$m$, contractibility of the filled $2$-complex, topological recognition
$X_m\cong_{\topcat} S^4$ from finite open-book instructions, and locally flat
tubular $2$-sphere meridian realization in $S^4$, together with the absence of
any total computable upper bound on the conjugate width of $x$ over $m^{\pm 1}$
on positive instances. Theorem~\ref{thm:trans} uses a stronger promise problem
$\mathbf{H}$ on a fixed one-relator group $\Gamma$. Proposition~\ref{prop:mv-to-H}
derives it using the specific word encoding of~\cite{MV2026}.
Theorem~\ref{thm:trans} restricts $\phi$ to $\phi_0\circ\tau_w$ with
$\tau_w$ changing only $x_{n-2}\mapsto x_{n-2}w(x,y)$. The resulting $\phi$
agrees with the fixed reference $\phi_0$ on $F_n/\gamma_j F_n$ and on a preselected finite list of finite
characteristic quotients of $F_n$. Section~\ref{sec:checks} summarizes our
supplemental computational checks. Appendix~\ref{app:old} preserves an older
rank-four construction whose homology action consists of two
$\bigl(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\bigr)$ blocks and proves by
an explicit $\Z^2$ subgroup witness that word-hyperbolicity can fail on the basis input.
Appendix~\ref{app:pieces} gives a variable-rank variant satisfying the metric
small-cancellation condition $C'(1/\lambda)$ for any $\lambda\ge 6$. Neither
the ordinary nor the stable Andrews--Curtis conjecture, nor smooth $S^4$
recognition, is resolved here.

\section{Methodology}\label{sec:methodology}

Fereydoun Memarzanjany directed this research project. The following
tools contributed to the work.
\begin{enumerate}
\item \emph{OpenAI GPT-6.3 Astra} sessions contributed the earlier
interpolations and rank-four construction, the retained-row lift, the
all-ranks companion action, the one-image refinement, the small-cancellation
estimates, geometric arguments, literature research and computational tests.
\item \emph{Google Gemini 4 Carbon} consolidated the draft, supplied details
of the two constructions and the geometric proofs, discussed the rank-four
obstruction, checked literature and wrote a further Python test suite.
\item A separate \emph{OpenAI GPT-6.3 Astra} review session examined the
preceding draft and its sources, replayed the tests, and revised the proofs,
scope, examples, proof references and exposition here.
\item \emph{Python 3.12.3} supported finite checks, including directed move
replay. These checks are supplemental. The arguments use the cited theorems,
with the additional undecidability inputs isolated in Section~\ref{sec:decision}.
\end{enumerate}

\subsection*{Formal verification limits and data availability}
No Lean verification of the new results is claimed. The authors of
\cite[\S1.3]{MV2026} describe a Lean formalization of their Magic Word
Theorem. A separate unpublished Lean~4.37.1 project directed by the author,
\emph{Meridian markings in a fixed two-knot group}, treats the fixed group of
\eqref{eq:fixed-R}, including finite-image agreement and a halting reduction.
Earlier Lean~4.34.1 work on labelled oriented trees also informed the
background. Our argument for Proposition~\ref{prop:mv-to-H} uses the
preprint construction directly. We use no unpublished proof as an
input. The formulas, named examples and test descriptions are given below.
The supplemental benchmark, scripts and replay records are held privately.
Exact tape lengths depend on the move choices and are not minimality claims.

\section{Two routes to the interpolating relator}\label{sec:construction}

Throughout this section we write $F=F(x,y)$ and take normal closures $\nc{\,\cdot\,}$
inside $F$ unless another ambient group is subscripted.

\subsection{Retained-row substitution and lower-central normalization}\label{subsec:donor}

\begin{lemma}[Substitution modulo a retained row]\label{lem:donor}
Let $(r_1,\ldots,r_k)$ be an ordered tuple in a free group $\widetilde{F}$. If
$j\in\{1,\ldots,k\}$ is fixed and $r_i'=r_i\delta$ with $i\ne j$ and
$\delta\in\nc{r_j}_{\widetilde{F}}$, then
\[
(r_1,\ldots,r_i,\ldots,r_k)\ac(r_1,\ldots,r_i',\ldots,r_k)
\]
by ordinary moves in $\widetilde{F}$ that leave every entry other than slot $i$
unchanged at the end. Given the promise $\delta\in\nc{r_j}_{\widetilde{F}}$,
such a move sequence can be computed effectively. In particular, in
$F(x,y,m)$, if a retained row equals $m w^{-1}$ with $w\in F(x,y)$, ordinary
moves replace $m$ by $w$ in every other row while preserving $m w^{-1}$.
\end{lemma}

\begin{proof}
Factor $\delta=\prod_{s=1}^\ell g_s r_j^{\epsilon_s} g_s^{-1}$ in $\widetilde{F}$
with $g_s\in\widetilde{F}$ and $\epsilon_s\in\{\pm 1\}$. For $s=1,\ldots,\ell$,
invert row $j$ if $\epsilon_s=-1$, conjugate row $j$ by $g_s$, right-multiply
row $i$ by row $j$, and undo the conjugation and optional inversion on row $j$.
To compute the factorization effectively from the promise
$\delta\in\nc{r_j}_{\widetilde{F}}$, enumerate formal products of conjugates of
$r_j^{\pm 1}$ and test free equality. The finite alphabet occurring in $r_j$
and $\delta$ suffices by retraction onto those letters. The enumeration
terminates by hypothesis. For $r_j=m w^{-1}$ with $w\in F(x,y)$,
each replacement $m^{\pm 1}\mapsto w^{\pm 1}$ inside a word $A(x,y,m)$ changes
$A$ on the right by a conjugate of $(m w^{-1})^{\mp 1}$.
\end{proof}

Define the elements
\begin{equation}\label{eq:uc-def}
u=y^{-1}x,\qquad c=x^{-1}y^2
\end{equation}
in $F=F(x,y)$. Since $u c=y$ and $u c u=x$, the pair $(u,c)$ is a free basis of
$F$, with exponent vectors $[u]_{\ab}=(1,-1)$ and $[c]_{\ab}=(-1,2)$ in
$(x,y)$-coordinates ($\det=2-1=1$).
For context, Guyot~\cite[Theorem~1.3]{Guyot2018} characterizes
Andrews--Curtis equivalence of normally generating tuples of equal length at least two in finitely
generated soluble groups via abelianization. We give the lower-central
calculation explicitly to keep track of the retained row in the free group.
\begin{lemma}[Abelian and lower-central normalization]\label{lem:lcs-norm}
Let $P=\langle x,y\mid p,q\rangle$ be unimodular.
\begin{enumerate}
\item\label{itm:norm-ab} By elementary integer row reduction lifted to ordinary
Andrews--Curtis moves in $F$, one effectively obtains $(p,q)\ac(R,S)$ with
$[R]_{\ab}=[u]_{\ab}=(1,-1)$ and $[S]_{\ab}=[c]_{\ab}=(-1,2)$.
\item\label{itm:norm-lcs} For any prescribed integer $j\ge 2$, one can further
arrange effectively by ordinary moves in $F$ that
\begin{equation}\label{eq:norm}
R\equiv u,\qquad S\equiv c \pmod{\gamma_j F}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~\eqref{itm:norm-ab} holds because $\GL_2(\Z)$ is generated by row
transpositions, row sign changes, and elementary row additions, each of which
lifts to derived ordinary moves by Definition~\ref{def:ac}\eqref{itm:ac-ord}.
This already establishes~\eqref{eq:norm} for $j=2$ since
$\ker(F\to F_{\ab})=\gamma_2 F$.

For part~\eqref{itm:norm-lcs}, proceed by induction on $i\in\{2,\ldots,j-1\}$,
assuming $R\equiv u$ and $S\equiv c\pmod{\gamma_i F}$. Because $(u,c)$ is a
free basis of $F$, standard commutator identities and the inclusion
$[\gamma_a F,\gamma_b F]\subseteq\gamma_{a+b}F$ express $u^{-1}R\in\gamma_i F$
modulo $\gamma_{i+1}F$ as a product of signed simple left-normed commutators of
weight $i$ in $\{u,c\}$. Every nontrivial weight-$i$ commutator ($i\ge 2$)
involves both $u$ and $c$. In each such commutator factor $C(u,c)$, replace one
occurrence of $c$ by $S$ to obtain a word $\widetilde{C}$. In the quotient
$F/\nc{S}$, the image of $S$ is $1$, so that commutator slot becomes $1$ and
$\widetilde{C}$ collapses from the inside out to $1$; hence
$\widetilde{C}\in\nc{S}$. On the other hand, since $S\equiv c\pmod{\gamma_2 F}$,
multilinearity of weight-$i$ commutators on the associated graded Lie ring
$\bigoplus_{k\ge 1}\gamma_k F/\gamma_{k+1}F$ gives
$\widetilde{C}\equiv C(u,c)\pmod{\gamma_{i+1}F}$. Applying Lemma~\ref{lem:donor}
with retained second row $S$ multiplies $R$ on the right by the inverse of the
product of the factors $\widetilde{C}^{\pm 1}$, achieving
$R\equiv u\pmod{\gamma_{i+1}F}$ while keeping $S$ fixed. Repeating the
symmetric step on $c^{-1}S$---replacing one occurrence of $u$ in each
weight-$i$ commutator by the updated $R\equiv u\pmod{\gamma_{i+1}F}$---yields
$S\equiv c\pmod{\gamma_{i+1}F}$ while preserving $R$. At each stage, the
commutator decomposition and the witness of membership in $\gamma_{i+1}F$
(which is recursively enumerable from its definition) are found effectively by
dovetailing formal expressions and testing free equality in $F$.
\end{proof}

\subsection{First route: simultaneous lifting at arbitrary depth \texorpdfstring{$j\ge 2$}{j >= 2}}\label{subsec:route-lift}

Set
\begin{equation}\label{eq:dhD-def}
d=x y^{-1} x^{-1} y,\qquad D=d R,\qquad h=x^{-1} d^{-1} y^2,\qquad K=\nc{D}\lhd F,
\end{equation}
where $[R]_{\ab}=(1,-1)$ and $[S]_{\ab}=(-1,2)$ as in
Lemma~\ref{lem:lcs-norm}\eqref{itm:norm-ab}. Note that
$[h]_{\ab}=(-1,2)=[S]_{\ab}$, so $h^{-1}S\in F'=\gamma_2 F$. Let
$\pi\colon F\twoheadrightarrow\Gamma=F/\nc{R}$ be the quotient homomorphism,
and write $\calR(\Gamma)$ for the finite residual of $\Gamma$, the intersection
of all finite-index normal subgroups of $\Gamma$.

\begin{lemma}[Simultaneous lifting lemma]\label{lem:lift}
For every integer $j\ge 2$,
\begin{equation}\label{eq:lift-derived}
\pi(K\cap\gamma_j F)=\Gamma'.
\end{equation}
Moreover, if $N\lhd F$ is any normal subgroup of finite index, then
$\pi(K\cap\gamma_j F\cap N)$ contains $\calR(\Gamma)$.
\end{lemma}

\begin{proof}
Since $\pi(R)=1$, we have $\pi(D)=\pi(d)$. In $F=F(x,y)$ the commutator
$d=[x,y^{-1}]$ normally generates $F'$, so $\pi(K)=\nc{\pi(d)}_\Gamma=\pi(F')=\Gamma'$.
Because $[R]_{\ab}=(1,-1)$ is primitive in $\Z^2$, the abelianization
$\Gamma_{\ab}\cong\Z^2/\Z(1,-1)\cong\Z$ is cyclic. For any group $\Gamma$ with
cyclic abelianization, $\gamma_2\Gamma=\gamma_3\Gamma$: indeed, in
$Q=\Gamma/\gamma_3\Gamma$ the commutator subgroup $[Q,Q]$ is central and
$Q/[Q,Q]$ is cyclic, so choosing a cyclic lift $t\in Q$ writes every element as
$t^a z$ ($a\in\Z$, $z\in Z(Q)$), forcing $[Q,Q]=1$. Now set $K_1=K$ and
$K_{m+1}=[K_m,F]$ for $m\ge 1$. By induction, $K_m\subseteq K\cap\gamma_m F$
and $\pi(K_{m+1})=[\pi(K_m),\Gamma]=[\Gamma',\Gamma]=\gamma_3\Gamma=\Gamma'$.
Thus $\Gamma'=\pi(K_j)\subseteq\pi(K\cap\gamma_j F)\subseteq\pi(\gamma_j F)=\Gamma'$,
proving~\eqref{eq:lift-derived}.

For the second assertion, put $H=K\cap\gamma_j F\lhd F$. Since $[F:N]<\infty$,
we have $[H:H\cap N]=[HN:N]\le[F:N]<\infty$. Because $H\cap N\lhd F$ and $\pi$
is surjective, $J=\pi(H\cap N)$ is normal in $\Gamma$, lies in $\pi(H)=\Gamma'$,
and satisfies $[\Gamma':J]\le[H:H\cap N]\le[F:N]<\infty$. Hence $A=\Gamma/J$ is
an extension $1\to E\to A\to\Gamma/\Gamma'\cong\Z\to 1$ with $E=\Gamma'/J$
finite. Choosing a lift $t\in A$ of a generator of $\Z$, conjugation by $t$
permutes the finite group $E$, so $t^r$ centralizes $E$ for $r=|\Aut(E)|\ge 1$.
For each integer $k\ge 1$, the cyclic subgroup $C_k=\langle t^{rk}\rangle$ is
centralized by both $E$ and $t$, hence is normal in $A$ of finite index
$|E|\cdot rk$, and $\bigcap_{k\ge 1} C_k=\{1\}$ because $E\cap\langle t\rangle=\{1\}$.
Therefore $\Gamma/J$ is residually finite, which implies $\calR(\Gamma)\subseteq J$.
\end{proof}

In the general lower-central route at preselected depth $j\ge 2$, normalize
$(p,q)\ac(R,S)$ to satisfy~\eqref{eq:norm} via Lemma~\ref{lem:lcs-norm}\eqref{itm:norm-lcs}.
Since $h^{-1}S\in F'$, we have $\pi(h^{-1}S)\in\Gamma'$. By
Lemma~\ref{lem:lift}, there exists $v\in K\cap\gamma_j F$ with
$\pi(v)=\pi(h^{-1}S)$. Put $T=h v$. Then $T$ satisfies all three conditions
\begin{equation}\label{eq:interp}
T\equiv S\pmod{\nc{R}},\qquad
T\equiv h\pmod{\nc{D}},\qquad
T\equiv h\pmod{\gamma_j F}.
\end{equation}
Finding $v$ and $T$ is effective without any word-problem oracle for $\Gamma$:
dovetail triples consisting of a product of conjugates of $D^{\pm 1}$ in $F$, a
weight-$j$ commutator expression in $F$, and a product of conjugates of
$R^{\pm 1}$ in $F$, halting when the first two freely equal $v$ and the third
freely equals $(h v)^{-1}S$ in $F$. Lemma~\ref{lem:lift} guarantees termination.

\subsection{Second route: direct signed-commutator factorization at depth \texorpdfstring{$j=2$}{j = 2}}\label{subsec:route-direct}

When one requires Theorem~\ref{thm:main}\eqref{itm:main-hyp}--\eqref{itm:main-ribbon}
and the faithful representation of~\eqref{itm:main-nilp-lin} without fixing a
higher nilpotent action ($j\ge 3$), there is a direct combinatorial construction
of $T$ at $j=2$ that avoids witness enumeration. It also explains a sign-sum
pitfall in naive commutator substitution.

\begin{proposition}[Direct swap route at $j=2$]\label{prop:direct-route}
Let $(R,S)$ be obtained from $(p,q)$ by abelian row reduction alone
(Lemma~\ref{lem:lcs-norm}\eqref{itm:norm-ab}), so $[R]_{\ab}=(1,-1)$ and
$[S]_{\ab}=(-1,2)$.
\begin{enumerate}
\item\label{itm:direct-sign} Factor $h S^{-1}\in F'$ as a product
$\prod_{i=1}^r f_i d^{\eta_i} f_i^{-1}$ ($\eta_i\in\{\pm 1\}$) by sorting
adjacent $x^{\pm 1}$- and $y^{\pm 1}$-letters, and let $e=\sum_{i=1}^r\eta_i$.
Replacing $S$ by the conjugate $S'=y^{-e}S y^e$ (an ordinary move) changes the
class of $h S^{-1}$ in $\gamma_2 F/\gamma_3 F\cong\Z$ from $d^e$ to $1$.
\item\label{itm:direct-T} Sorting $h(S')^{-1}$ therefore produces a
factorization
\begin{equation}\label{eq:direct-T}
h(S')^{-1}=\prod_{i=1}^m g_i d^{e_i} g_i^{-1}\quad\text{with}\quad
\sum_{i=1}^m e_i=0,\qquad
T:=\left(\prod_{i=1}^m g_i R^{-e_i} g_i^{-1}\right)S'.
\end{equation}
This word $T$ satisfies~\eqref{eq:interp} for $j=2$ (with $S'$ in place of $S$),
and in particular $[T]_{\ab}=[S']_{\ab}=(-1,2)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Every basic four-letter commutator $[y^{\pm 1},x^{\pm 1}]$ is a conjugate of
$d=[x,y^{-1}]$ or $d^{-1}=[y^{-1},x]$ in $F$, so moving $x^{\pm 1}$-letters
past $y^{\pm 1}$-letters writes any word of exponent $(0,0)$ explicitly as a
product of conjugates of $d^{\pm 1}$. In $F/\gamma_3 F$, $\gamma_2 F/\gamma_3 F$
is infinite cyclic generated by the central class of $d\equiv[y,x]\pmod{\gamma_3 F}$,
so $h S^{-1}\equiv d^e\pmod{\gamma_3 F}$. Since $y x^{-1}=x^{-1}y d^{-1}$ in $F$
and $[S]_{\ab}=(-1,2)$ has $x$-exponent $-1$, conjugating $S$ by $y^k$ ($k\in\Z$)
satisfies $y^k S y^{-k}\equiv S d^{-k}\pmod{\gamma_3 F}$, whence
\[
h(y^k S y^{-k})^{-1}\equiv h(d^k S^{-1})\equiv d^{e+k}\pmod{\gamma_3 F}.
\]
Setting $k=-e$ yields $h(S')^{-1}\equiv 1\pmod{\gamma_3 F}$, so any commutator
factorization~\eqref{eq:direct-T} of $h(S')^{-1}$ has $\sum_{i=1}^m e_i=0$,
proving~\eqref{itm:direct-sign}.

For~\eqref{itm:direct-T}, modulo $\nc{R}$ each factor $g_i R^{-e_i} g_i^{-1}$
vanishes, giving $T\equiv S'\pmod{\nc{R}}$. Modulo $\nc{D}$, the relation
$D=d R\equiv 1$ gives $R^{-1}\equiv d$, so
$T\equiv\bigl(\prod_{i=1}^m g_i d^{e_i} g_i^{-1}\bigr)S'=h(S')^{-1}S'=h\pmod{\nc{D}}$.
Finally, in $F_{\ab}$,
\[
[T]_{\ab}=-\Bigl(\sum_{i=1}^m e_i\Bigr)[R]_{\ab}+[S']_{\ab}=0+[S']_{\ab}=(-1,2)=[h]_{\ab},
\]
so $T\equiv h\pmod{\gamma_2 F}$.
\end{proof}

\begin{remark}[Distinction between the two routes]\label{rem:two-routes}
Without the preliminary conjugation $S\mapsto y^{-e}S y^e$ in
Proposition~\ref{prop:direct-route}, replacing $d^{e_i}$ by $R^{-e_i}$ shifts
$[T]_{\ab}$ by $-e[R]_{\ab}=-e(1,-1)$, altering the homology matrix $\phi_*$:
already on the basis pair $(R,S)=(u,c)$, one has $h c^{-1}=x^{-1}d^{-1}x$ with
$e=-1\ne 0$, whereas $S'=y c y^{-1}=y x^{-1}y$ gives
$h(S')^{-1}=(x^{-1}d^{-1}x)(y x^{-1}d x y^{-1})$ with sign sum zero and the
nine-letter word $T=x^{-1}y^{-1}x^2 y x^{-2}y^2$ of Example~\ref{ex:basis-n3}.
Here the choice of conjugators matters. The words $y x^{-1}$ and $x^{-1}y$
conjugate $d$ to the same element, but after replacing $d$ by $R^{-1}$ they
need not do so. The two procedures have different guarantees.
\begin{enumerate}
\item The \emph{direct swap route} (Proposition~\ref{prop:direct-route}) uses
only Euclidean row reduction, one $y^{-e}$-conjugation, and deterministic
letter sorting. It gives explicit ordinary moves at $j=2$ without imposing
agreement on higher lower-central quotients.
\item The \emph{simultaneous lifting route} (Section~\ref{subsec:route-lift},
Lemma~\ref{lem:lift}) uses recursive enumeration in $F$ to enforce
$R\equiv u$ and $T\equiv h\pmod{\gamma_j F}$ at any preselected $j\ge 2$.
In Theorem~\ref{thm:trans} we use the same lemma with fixed $R_0$ to lift a
\emph{difference} relative to $T_0$ and a finite-index normal subgroup.
In that application we do not normalize $R_0$ to $u$ at depth $j$.
\end{enumerate}
Once $(R,T)$ satisfies~\eqref{eq:interp} (at the chosen $j\ge 2$, with $S$
denoting the final normalized second row and $R\equiv u\bmod\gamma_j F$), every subsequent construction in
Sections~\ref{sec:kernel}--\ref{sec:geometry} applies verbatim to $(R,T)$.
\end{remark}

\section{The free-by-cyclic presentation and its paired fillings}\label{sec:kernel}

Fix $n\ge 3$ and let $F_n$ have the ordered free basis
$(y,x_0,x_1,\ldots,x_{n-2})$, where we write $x=x_0$ and $a=x_1$. (When $n=3$,
the ordered basis is $(y,x_0,x_1)=(y,x,a)$ and $x_{n-2}=a$.) Given $(R,T)$ in
$F(x,y)$ satisfying~\eqref{eq:interp} with $[R]_{\ab}=(1,-1)$ and
$[T]_{\ab}=(-1,2)$, define words $b,z\in F_n$ and an endomorphism
$\phi\colon F_n\to F_n$ by
\begin{equation}\label{eq:bz}
\begin{gathered}
b=x a^{-1} y\,R(a,y),\qquad z=a b^{-1} y\,T(a,b),\\
\phi(y)=b,\qquad \phi(x_i)=x_{i+1}\quad(0\le i<n-2),\qquad \phi(x_{n-2})=z.
\end{gathered}
\end{equation}

\begin{lemma}[Automorphism, homology matrix, and nilpotent invariance]\label{lem:aut-fn}
For every $n\ge 3$, the endomorphism $\phi$ of~\eqref{eq:bz} belongs to
$\Aut(F_n)$. In the ordered basis $(y,x_0,x_1,\ldots,x_{n-2})$ of
$H_1(F_n;\Z)\cong\Z^n$, its induced matrix $\phi_*$ sends each of the first
$n-1$ basis vectors to the next and sends $x_{n-2}$ to $y+x_0$; thus $\phi_*$
is the companion matrix of $f(t)=t^n-t-1$, and $\det(I-\phi_*)=f(1)=-1$. If
$(R,S)$ satisfies~\eqref{eq:norm} and $T$ satisfies~\eqref{eq:interp} at depth $j\ge 2$, then
the automorphism of $F_n/\gamma_j F_n$ induced by $\phi$ coincides with that
obtained from the fixed pair $(R,T)=(u,h)$.
\end{lemma}

\begin{proof}
Because $n\ge 3$, the generator $a=x_1=\phi(x_0)$ appears explicitly among the
images $(b,x_1,\ldots,x_{n-2},z)$. Define $\psi\colon F_n\to F_n$ by setting
\[
Y=y x_0^{-1} x_{n-2}\,T(x_0,y)^{-1},\qquad
X=y\,R(x_0,Y)^{-1} Y^{-1} x_0,
\]
and putting $\psi(y)=Y$, $\psi(x_0)=X$, and $\psi(x_{i+1})=x_i$ for
$0\le i<n-2$. Direct cancellation gives $\psi(\phi(x_i))=x_i$ ($0\le i<n-2$),
\[
\begin{aligned}
\psi(\phi(x_{n-2}))&=\psi(a b^{-1} y\,T(a,b))\\
&=x_0 y^{-1}\bigl(y x_0^{-1} x_{n-2}\,T(x_0,y)^{-1}\bigr)T(x_0,y)=x_{n-2},
\end{aligned}
\]
and $\psi(\phi(y))=X x_0^{-1} Y\,R(x_0,Y)=y$. Conversely, $\phi(\psi(x_k))=x_k$
for $1\le k\le n-2$, $\phi(Y)=b a^{-1} z\,T(a,b)^{-1}=y$, and
$\phi(X)=b\,R(a,\phi(Y))^{-1}\phi(Y)^{-1}a=b\,R(a,y)^{-1}y^{-1}a=x_0$. Hence
$\psi=\phi^{-1}$ and $\phi\in\Aut(F_n)$.

In $H_1(F_n;\Z)$, $[R(a,y)]=[a]-[y]$ and $[T(a,b)]=-[a]+2[b]$, so
\[
\phi_*([y])=[b]=[x_0]-[a]+[y]+([a]-[y])=[x_0],
\]
$\phi_*([x_i])=[x_{i+1}]$ for $0\le i<n-2$, and
\[
\phi_*([x_{n-2}])=[z]=[a]-[b]+[y]+(-[a]+2[b])=[y]+[b]=[y]+[x_0].
\]
This is the companion matrix of $f(t)=t^n-t-1$, with $\det(I-\phi_*)=f(1)=-1$.
Finally, homomorphic word substitution preserves the lower central series, so
$R\equiv u$ and $T\equiv h\pmod{\gamma_j F(x,y)}$ imply that $b$ and $z$ are
congruent modulo $\gamma_j F_n$ to the words defined with $(u,h)$.
\end{proof}

In the mapping torus $G=F_n\rtimes_\phi\langle m\rangle$ with defining relations
$m w m^{-1}=\phi(w)$ ($w\in\{y,x_0,\ldots,x_{n-2}\}$), write
$w_k=m^k w m^{-k}$ for $w\in\{x,y\}$ and $k\in\Z$. The relations
$m x_i m^{-1}=x_{i+1}$ ($0\le i<n-2$) identify $x_k=m^k x m^{-k}$ for
$1\le k\le n-2$, and then $m x_{n-2} m^{-1}=x_{n-1}$. Eliminating the
generators $x_1,\ldots,x_{n-2}$ and substituting $b=y_1$ into the last relation
from $y_1=\phi(y)=b$ yields the three-generator, two-relator presentation
$Q=\langle x,y,m\mid U,V\rangle$ with
\begin{equation}\label{eq:UV}
U=y_1^{-1} x x_1^{-1} y\,R(x_1,y),\qquad
V=x_{n-1}^{-1} x_1 y_1^{-1} y\,T(x_1,y_1).
\end{equation}
Because $\det(I-\phi_*)=-1$, $G_{\ab}\cong\Z$ is generated freely by the class
of $m$, and $F_n=\ker(G\to G_{\ab})$. Normal forms $w m^k$ ($w\in F_n$,
$k\in\Z$) give an immediate uniform word algorithm in $G$ from $(R,T)$.

\begin{proposition}[Paired ordinary Andrews--Curtis reductions]\label{prop:two-paths}
With $Q=\langle x,y,m\mid U,V\rangle$ defined by~\eqref{eq:UV} and
$\mu=m x^{-1}$, there are explicit ordinary paths
$(U,V,m)\ac(p,q,m)$ and $(U,V,\mu)\ac(x,y,m)$ in $F(x,y,m)$, and explicit
two-row paths $(U|_{m=1},V|_{m=1})\ac(p,q)$ and $(U|_{m=x},V|_{m=x})\ac(x,y)$
in $F(x,y)$. No change of ambient free generators occurs in either path.
\end{proposition}

\begin{proof}
At $m=1$ we have $x_1=x_{n-1}=x$ and $y_1=y$, so
\[
\begin{aligned}
U|_{m=1}&=y^{-1}x x^{-1}y\,R(x,y)=R(x,y),\\
V|_{m=1}&=x^{-1}x y^{-1}y\,T(x,y)=T(x,y).
\end{aligned}
\]
Since $T\equiv S\pmod{\nc{R}}$ by~\eqref{eq:interp}, Lemma~\ref{lem:donor}
with retained first row $R$ gives $(R,T)\ac(R,S)$. Here $S$ denotes the final
normalized row, including the preliminary conjugation of Proposition~\ref{prop:direct-route}
when used. Reverse all normalization steps, undoing a right product by
inverting the donor, multiplying and restoring the donor. This gives
$(R,S)\ac(p,q)$ in $F(x,y)$. Carrying $m$ as a third row, first use
Lemma~\ref{lem:donor} to substitute $m=1$ in $U$ and $V$. Thus
$(U,V,m)\ac(R,T,m)\ac(p,q,m)$ in $F(x,y,m)$.

At $m=x$ we have $x_k=x^k x x^{-k}=x$ for every $k\ge 1$ and $y_1=x y x^{-1}$,
while $T(x_1,y_1)=m T(x,y)m^{-1}$ specializes to $x T(x,y)x^{-1}$. Hence
\[
U|_{m=x}=(x y^{-1} x^{-1})x x^{-1}y\,R(x,y)=d R(x,y)=D,
\]
\[
V|_{m=x}=x^{-1}x(x y^{-1}x^{-1})y\,x T(x,y)x^{-1}=d\,x T(x,y)x^{-1}.
\]
Because $T\equiv h\pmod{\nc{D}}$ and $\nc{D}$ is normal in $F(x,y)$, we have
$d\,x T(x,y)x^{-1}\equiv d\,x h x^{-1}\pmod{\nc{D}}$. Using definition~\eqref{eq:dhD-def}
of $h=x^{-1}d^{-1}y^2$, we compute
\[
d\,x h x^{-1}=d\,x(x^{-1}d^{-1}y^2)x^{-1}=y^2 x^{-1}.
\]
Applying Lemma~\ref{lem:donor} with retained first row $D$ yields the two-row
equivalence $(D,d\,x T(x,y)x^{-1})\ac(D,y^2 x^{-1})$ in $F(x,y)$. Next, retaining the
second row $y^2 x^{-1}=(x y^{-2})^{-1}$, substitute $x=y^2$ into the first row
$D=d(x,y)R(x,y)$: then $d(y^2,y)=y^2 y^{-1} y^{-2} y=1$, and since
$R(x,y)\in F(x,y)$ has exponent vector $(1,-1)$, replacing $x$ by $y^2$ reduces
$R(y^2,y)$ freely to $y^{2(1)+(-1)}=y$. Thus $(D,y^2 x^{-1})\ac(y,y^2 x^{-1})$.
Retaining $y$, erase $y^2$ from the second row, invert $x^{-1}$ to $x$, and
transpose the two rows to obtain $(x,y)$ in $F(x,y)$. In $F(x,y,m)$, retaining
$\mu=m x^{-1}$ first substitutes $m=x$ into $(U,V)$ by Lemma~\ref{lem:donor}
to reach $(D,d\,x T x^{-1},m x^{-1})\ac(x,y,m x^{-1})$, after which one right
multiplication by row $x$ turns $m x^{-1}$ into $m$.
\end{proof}

\begin{lemma}[Asphericity and contractibility criterion]\label{lem:aspherical}
For every $n\ge 3$ and unimodular $P$, the two-cell presentation complex $K_Q$
of $Q=\langle x,y,m\mid U,V\rangle$ is aspherical. Both filled presentation
complexes $K_{(U,V,m)}$ and $K_{(U,V,\mu)}$ are acyclic; $K_{(U,V,\mu)}$ is
always contractible, whereas $K_{(U,V,m)}$ is contractible if and only if
$G(P)=1$.
\end{lemma}

\begin{proof}
Adjoining the eliminated generators $x_1,\ldots,x_{n-2}$ together with their
defining $2$-cells $x_k^{-1}m^k x m^{-k}$ is a sequence of elementary
expansions. Slide $U,V$ over the defining cells to use $x_1$ and $x_{n-2}$.
Slide $V$ over $U$ to substitute $b$ for $y_1$. Starting with the largest $k$
and descending to $2$, slide each defining row over its predecessor to replace
$m^{k-1}x m^{1-k}$ by $x_{k-1}$. Up to orientations and cyclic permutations,
this gives the mapping-torus complex $T_\varphi$ of a rose homotopy equivalence
$\varphi\colon\bigvee^n S^1\to\bigvee^n S^1$ inducing $\phi$.
These moves preserve homotopy type. The infinite cyclic cover of
$T_\varphi$ is the bi-infinite mapping telescope of $\varphi$; any map
$S^q\to\widetilde{T}_\varphi$ ($q\ge 2$) has compact image contained in a
finite subtelescope, which deformation retracts onto its terminal rose
$\bigvee^n S^1$. Since $\pi_q(\bigvee^n S^1)=0$ for $q\ge 2$, $T_\varphi$ and
$K_Q$ are aspherical.

Attaching a third $2$-cell along $m$ or $\mu=m x^{-1}$ yields a $2$-complex of
Euler characteristic $1-3+3=1$ whose first integral homology vanishes because
$G_{\ab}=\Z[m]$ and $[m]=[\mu]$ there; hence $H_2=0$ as well, so both filled
complexes are acyclic. By the Hurewicz and Whitehead theorems, an acyclic
$2$-complex is contractible if and only if its fundamental group is trivial.
Since $\pi_1(K_{(U,V,\mu)})=G(\mu)=1$ and $\pi_1(K_{(U,V,m)})=G(m)\cong G(P)$,
the assertions follow.
\end{proof}

\newpage
\begin{example}[Explicit rank-three presentation on the basis input]\label{ex:basis-n3}
Let $P=\langle x,y\mid x,y\rangle$ and $n=3$. Using uppercase letters for
inverses ($X=x^{-1}$, $Y=y^{-1}$, $M=m^{-1}$), Proposition~\ref{prop:direct-route}
normalizes $(x,y)\ac(R,S')=(Yx,yXy)$ in $7$ elementary moves and produces the
nine-letter interpolant $T=XYxxyXXyy$. Equation~\eqref{eq:UV} then gives the
unreduced $12$- and $23$-letter substitution words
$U_{\mathrm{raw}}=m Y M x m X M y Y m x M$ and
$V_{\mathrm{raw}}=m^2 X M^2 m x M m Y M y m X Y x^2 y X^2 y^2 M$, which freely
reduce to the $4$- and $19$-letter relators
\[
U=m Y M x,\qquad
V=m^2 X M x Y M y m X Y x^2 y X^2 y^2 M.
\]
The recorded paths have $74+11=85$ elementary moves for
$(U,V,m)\ac(Yx,yXy,m)\ac(x,y,m)$ and $101$ for $(U,V,mX)\ac(x,y,m)$.
Indeed the forward normalization inverts the first row, multiplies it
by the second and inverts it again, repeats with the roles interchanged,
and conjugates the second row by $y$. Reversing its two products costs
three moves each under Definition~\ref{def:ac}.
\end{example}

\begin{example}[Unimodular negative control in $A_5$]\label{ex:negative}
Consider $P=\langle x,y\mid p,q\rangle$ with $p=x^2 y^{-3}$ and
$q=y^3(y x^{-1})^5$. The exponent rows $(2,-3)$ and $(-5,8)$ have determinant
$2\cdot 8-(-3)(-5)=1$, so $P$ is unimodular. In the alternating group $A_5$
acting on $\{0,1,2,3,4\}$, put $\bar{x}=(1\,2)(3\,4)$ and $\bar{y}=(0\,1\,3)$,
so, composing right to left, $\bar{y}\bar{x}^{-1}=(0\,1\,2\,3\,4)$ has order $5$. Setting $\bar{m}=1$
defines a homomorphism $G(Q)\twoheadrightarrow\langle\bar{x},\bar{y}\rangle\le A_5$
that kills $m$ while sending $x$ and $\mu=m x^{-1}$ to $\bar{x}\ne 1$. Thus $m$
fails to normally generate $G(Q)$, whereas $(U,V,\mu)\ac(x,y,m)$ still holds by
Proposition~\ref{prop:two-paths}.
\end{example}

\subsection{Transfer of ordinary and stable Andrews--Curtis questions}\label{subsec:ac-transfer}

\begin{proposition}[Exact Andrews--Curtis equivalences]\label{prop:ac-transfer}
Fix $n\ge 3$ and let $Q=\langle x,y,m\mid U,V\rangle$ be produced from a
unimodular $P=\langle x,y\mid p,q\rangle$ by~\eqref{eq:UV}.
\begin{enumerate}
\item\label{itm:act-2} The two-row specialization $(U|_{m=1},V|_{m=1})$ is
ordinarily Andrews--Curtis trivial in $F(x,y)$ if and only if $(p,q)$ is.
\item\label{itm:act-3} The filled triple $(U,V,m)$ is ordinarily
Andrews--Curtis trivial in $F(x,y,m)$ if and only if the once-stabilized triple
$(p,q,m)$ is ordinarily Andrews--Curtis trivial in $F(x,y,m)$.
\item\label{itm:act-stab} The filled triple $(U,V,m)$ is stably
Andrews--Curtis trivial if and only if $P$ is stably Andrews--Curtis trivial.
In particular, at any single fixed $n\ge 3$, stable Andrews--Curtis triviality
of $(U,V,m)$ for all instances in which $m$ normally generates $G(Q)$ is
equivalent to the full two-generator stable Andrews--Curtis conjecture.
\end{enumerate}
\end{proposition}

\begin{proof}
Items~\eqref{itm:act-2} and~\eqref{itm:act-3} follow immediately from
$(U|_{m=1},V|_{m=1})\ac(p,q)$ and $(U,V,m)\ac(p,q,m)$ in
Proposition~\ref{prop:two-paths}. Item~\eqref{itm:act-stab} follows because
adjoining or deleting the isolated pair $(m,m)$ is a permitted stabilization
move in Definition~\ref{def:ac}\eqref{itm:ac-stab}, and $m$ normally generates
$G(Q)$ if and only if $G(P)=1$. Note that no step cancels the spare pair $m$
from an arbitrary rank-three ordinary trivialization of $(p,q,m)$.
\end{proof}

\section{Hyperbolicity and effective integral linearity}\label{sec:hyperbolic}

\begin{lemma}[Full irreducibility and atoroidality]\label{lem:spectral}
For every integer $n\ge 3$, any automorphism $\phi\in\Aut(F_n)$ whose induced
action $M=\phi_*$ on $H_1(F_n;\Z)$ has characteristic polynomial $f(t)=t^n-t-1$
has fully irreducible and atoroidal outer class $[\phi]\in\Out(F_n)$.
\end{lemma}

\begin{proof}
By Selmer's theorem~\cite[Theorem~1]{Sel1956}, $f(t)=t^n-t-1$ is irreducible
over $\Q$. Since $f(0)=f(1)=-1<0$ and $f'(t)=n t^{n-1}-1>0$ on $[1,\infty)$
 while $f(t)\le t-t-1<0$ on $(0,1)$, $f$ has a unique nonnegative real root
$\lambda>1$, and $r^n-r-1>0$ for all $r>\lambda$. For any root
$\alpha\in\mathbb{C}\setminus\{\lambda\}$ of $f$, we have
$\alpha\notin[0,\infty)$, so the strict triangle inequality gives
$|\alpha|^n=|\alpha+1|<|\alpha|+1$, i.e., $|\alpha|^n-|\alpha|-1<0$, forcing
$|\alpha|<\lambda$. Consequently, for every integer $k\ge 1$, any field
automorphism $\sigma$ of the splitting field fixing $\lambda^k$ satisfies
$\sigma(\lambda)^k=\lambda^k$, hence $|\sigma(\lambda)|=\lambda$. Uniqueness
at this modulus gives $\sigma(\lambda)=\lambda$.
By Galois theory, $\Q(\lambda^k)=\Q(\lambda)$ has degree $n$ over $\Q$. Since
$\lambda^k$ is a root of the degree-$n$ characteristic polynomial of $M^k$,
that characteristic polynomial is irreducible over $\Q$ for every $k\ge 1$. If
some power $\phi^k$ ($k\ge 1$) preserved the conjugacy class of a proper
nontrivial free factor $H<F_n$, then $H_{\ab}\otimes\Q$ would be a proper
nonzero $M^k$-invariant subspace of $H_1(F_n;\Q)\cong\Q^n$ (inner automorphisms
act trivially on homology), a contradiction. Hence $[\phi]$ is fully
irreducible.

Suppose toward a contradiction that $[\phi]$ is not atoroidal, so $\phi$ admits
a nontrivial periodic conjugacy class in $F_n$. By the surface characterization
of Bestvina and Handel~\cite{BH1992}, recorded explicitly in
Kapovich and Pfaff~\cite[Proposition~2.25]{KP2015}, full irreducibility and
non-atoroidality imply that $[\phi]$ is induced by a pseudo-Anosov
homeomorphism $g\colon\Sigma\to\Sigma$ of a compact connected surface $\Sigma$
with \emph{a single boundary component} and $b_1(\Sigma)=n$. If $\Sigma$ is
nonorientable, $\Sigma$ is a punctured connected sum of $n$ projective planes,
so the boundary loop represents twice the sum of the crosscap generators in
$H_1(\Sigma;\Q)$ and is nonzero; invariance of $\partial\Sigma$ under $g$ would
force $M$ to have eigenvalue $\pm 1$, contradicting $f(1)=-1\ne 0$ and
$f(-1)=(-1)^n\ne 0$. If $\Sigma$ is orientable, then because $\partial\Sigma$
is connected, the algebraic intersection form on $H_1(\Sigma;\Q)$ is
nondegenerate and preserved by $g_*$ up to a sign $\epsilon\in\{\pm 1\}$.
Thus $M$ would be conjugate over $\Q$ to $\epsilon M^{-\mathsf{T}}$, forcing
$\tr(M)=\epsilon\tr(M^{-1})$. From $f(t)=t^n-t-1$ with $n\ge 3$ we read off
$\tr(M)=0$, while the reversed polynomial $-t^n f(t^{-1})=t^n+t^{n-1}-1$ gives
$\tr(M^{-1})=-1\ne 0$. Neither sign is possible, so $[\phi]$ is atoroidal.
\end{proof}

By Brinkmann's theorem~\cite[Theorem~1.2]{Bri2000}, atoroidality of
$\phi\in\Aut(F_n)$ implies that $G=F_n\rtimes_\phi\Z$ is word-hyperbolic.
Because $F_n$ and $\Z$ are torsion-free, the exact sequence
$1\to F_n\to G\to\Z\to 1$ shows that $G$ is torsion-free. Note that neither
property depends on whether $m$ normally generates $G$.

\subsection{Effective computation of a faithful integral representation}\label{subsec:linear}

Merely knowing abstractly that $G$ is $\Z$-linear would not suffice for an
algorithmic reduction supplying explicit matrices as part of its output. We
therefore prove full effectivity, asserting no uniform bound on the matrix
dimension $d$.

\begin{proposition}[Effective faithful $\SL_d(\Z)$ representation]\label{prop:linear}
There is a terminating algorithm which, given any presentation
$Q=\langle x,y,m\mid U,V\rangle$ constructed in Theorem~\ref{thm:main}, outputs
an integer $d\ge 1$ and three matrices $X,Y,M\in\SL_d(\Z)$ generating a
subgroup faithfully isomorphic to $G(Q)$ via $x\mapsto X$, $y\mapsto Y$,
$m\mapsto M$.
\end{proposition}

\begin{proof}
Since $G=F_n\rtimes_\phi\Z$ is word-hyperbolic and torsion-free, Hagen and
Wise~\cite[Theorem~A]{HW2015} prove that $G$ acts freely and cocompactly on a
$\mathrm{CAT}(0)$ cube complex. By Agol's theorem~\cite[Theorem~1.1]{Ag2013}, a
finite-index subgroup of $G$ is the fundamental group of a compact special cube
complex. Passing to a further finite cover via Haglund and
Wise~\cite[Proposition~3.10, Theorem~4.2 and Remark~2.10]{HaW2008}, we
obtain a finite-index subgroup $H\le G$ that is $\pi_1(X)$ for a finite
connected nonpositively curved $A$-special cube complex $X$. Its immersion
$f\colon X\to\calS(\Lambda)$ into the Salvetti complex is a local isometry
in the combinatorial sense on the $2$-skeleta. Fullness on link edges and
flagness extend this map over the higher cubes and give a local isometry. The graph
$\Lambda$ can be taken finite, and $\pi_1(\calS(\Lambda))$ is the right-angled Artin group $A(\Lambda)$.

We find such a subgroup and embedding without any external faithfulness oracle
by dovetailing three enumerations:
\begin{enumerate}
\item\label{itm:lin-1} Enumerate transitive permutation actions of the
three-generator presentation $Q$ on finite sets $\{1,\ldots,r\}$ ($r\ge 1$) by
checking that the images of $U$ and $V$ fix every point. For each valid
action, compute a left-coset transversal $g_1=1,g_2,\ldots,g_r$ and a finite
presentation of the point stabilizer $H_1=\operatorname{Stab}_G(1)$, together with words
in the stabilizer generators for each $g_k^{-1}z g_l$ with $z(l)=k$ and
$z\in\{x^{\pm 1},y^{\pm 1},m^{\pm 1}\}$, by Reidemeister--Schreier rewriting.
\item\label{itm:lin-2} Enumerate finite simple graphs $\Lambda=(V_\Lambda,E_\Lambda)$,
finite connected cube complexes $X$, and cubical maps
$f\colon X\to\calS(\Lambda)$ sending each abstract cube isometrically to
a cube of the same dimension. Retain only pairs $(X,f)$ such that at every
vertex $v\in X^{(0)}$ the cube-corner link $\operatorname{Lk}(v,X)$ is a
simplicial complex and the induced link map
$f_v\colon\operatorname{Lk}(v,X)\to\operatorname{Lk}(v_0,\calS(\Lambda))$ is
injective on vertices with image a full (induced) subcomplex of the flag
simplicial complex $\operatorname{Lk}(v_0,\calS(\Lambda))$. Since every full
subcomplex of a flag complex is flag, $X$ satisfies Gromov's nonpositive
curvature link condition, and $f$ is a local isometry of nonpositively curved
cube complexes~\cite[Remark~2.10]{HaW2008}. Lifting local geodesics to $\mathrm{CAT}(0)$
universal covers implies that $f_*\colon\pi_1(X)\to\pi_1(\calS(\Lambda))=A(\Lambda)$
is injective~\cite[Lemma~2.11]{HaW2008}. Compute an explicit
presentation of $\pi_1(X)$ from a maximal tree in $X^{(1)}$.
\item\label{itm:lin-3} Dovetail a search for mutually inverse homomorphisms
between the presentations of $H_1$ and $\pi_1(X)$. Enumerate generator
images in both directions. For each relator image and each discrepancy
between a generator and its round trip, require a product of conjugates of
signed relators in the appropriate target presentation, checked by free
reduction. Round trips need only agree in the presented groups. Thus every
isomorphism has finite witnesses. Virtual compact $A$-specialness guarantees
that a matching tuple $(r,H_1,X,\Lambda,f)$
is eventually found, producing an explicit injective homomorphism
$\iota\colon H_1\hookrightarrow A(\Lambda)$.
\item\label{itm:lin-4} Form the doubled simple graph $\widehat{\Lambda}$ having
two nonadjacent vertices $v^+,v^-$ for each $v\in V_\Lambda$ and all four edges
$\{u^\pm,v^\pm\}$ whenever $\{u,v\}\in E_\Lambda$. The right-angled Coxeter
group $W(\widehat{\Lambda})$ is the graph product over $\Lambda$ of infinite
dihedral vertex groups $D_\infty^{(v)}=\langle v^+,v^-\mid (v^+)^2=(v^-)^2=1\rangle$.
Sending each Artin generator $t_v$ of $A(\Lambda)$ to $v^+ v^-\in D_\infty^{(v)}$
embeds each infinite cyclic vertex group $\Z\hookrightarrow D_\infty^{(v)}$, so
any nonempty $\Lambda$-reduced syllable word in $A(\Lambda)$ maps to a nonempty
$\Lambda$-reduced syllable word in $W(\widehat{\Lambda})$; hence
$A(\Lambda)\hookrightarrow W(\widehat{\Lambda})$ is injective
(compare the different Coxeter enlargement in~\cite[p.~230, (4)]{DJ2000}). Now apply the Tits geometric representation of
$W(\widehat{\Lambda})$ on $\R^{2|V_\Lambda|}$ with standard basis
$\{e_s : s\in V_{\widehat{\Lambda}}\}$ and symmetric bilinear form $B(e_s,e_s)=1$,
$B(e_s,e_t)=0$ for commuting $s\ne t$, and $B(e_s,e_t)=-1$ for noncommuting
$s\ne t$. Each reflection $\sigma_s(w)=w-2B(w,e_s)e_s$ has integer entries in
$\{e_s\}$, and Tits's theorem~\cite[\S\S5.3--5.4]{Hum1990} proves that
$\sigma\colon W(\widehat{\Lambda})\hookrightarrow\GL_{2|V_\Lambda|}(\Z)$ is
faithful.
\item\label{itm:lin-5} Compose to obtain a faithful representation
$\rho_1\colon H_1\hookrightarrow\GL_m(\Z)$ ($m=2|V_\Lambda|$) and induce
$\rho_1$ from $H_1$ to $G$ using the transversal $g_1=1,g_2,\ldots,g_r$ from
Step~\eqref{itm:lin-1}, landing in $\GL_{rm}(\Z)$. Any $g\in\ker(\operatorname{Ind}_{H_1}^G\rho_1)$
must map the identity coset summand $g_1 H_1=H_1$ into itself (forcing
$g\in H_1$) and act trivially on that summand (forcing $\rho_1(g)=I_m$), so
$g=1$ by faithfulness of $\rho_1$. Finally, block-summing each matrix
$A\in\GL_{rm}(\Z)$ with the $1\times 1$ block $\det(A)^{-1}\in\{\pm 1\}$ embeds
$G$ faithfully into $\SL_d(\Z)$ with $d=rm+1$.
\end{enumerate}
Evaluating the induced representation on $x,y,m$ yields the required matrices.
\end{proof}

Lemma~\ref{lem:aut-fn}, Proposition~\ref{prop:two-paths},
Lemma~\ref{lem:spectral}, Brinkmann's theorem~\cite[Theorem~1.2]{Bri2000}, and
Proposition~\ref{prop:linear} establish Parts~\eqref{itm:main-hyp},
\eqref{itm:main-paths}, and~\eqref{itm:main-nilp-lin} of Theorem~\ref{thm:main}.
Part~\eqref{itm:main-ribbon} is proved in Proposition~\ref{prop:ribbon-disk}
below.

\section{Ribbon disks, Wirtinger stars, and paired surgeries}\label{sec:geometry}

\subsection{Smooth ribbon disk realization of the companion section}\label{subsec:ribbon}

\begin{proposition}[Marked smooth ribbon disk exterior]\label{prop:ribbon-disk}
For every presentation $Q=\langle x,y,m\mid U,V\rangle$ constructed in
Theorem~\ref{thm:main} and $\mu=m x^{-1}$, there exists a smooth ribbon disk
$D\subset B^4$ whose exterior $B^4\setminus\nu(D)$ is homotopy equivalent to
$K_Q$ (hence aspherical) and has marked group $(G(Q),\mu)$.
\end{proposition}

\begin{proof}
Change free generators of $F(x,y,m)$ to $(x,y,\mu)$ via the free-group
isomorphism $m=\mu x$; on presentation $2$-complexes this is induced by a
homotopy equivalence of the $1$-skeleton wedge of three circles extended over
the two $2$-cells. Under this identification, setting $\mu=1$ corresponds to
substituting $m=x$. By Proposition~\ref{prop:two-paths}, there is an explicit
sequence of two-row ordinary Andrews--Curtis moves in $F(x,y)$ taking
$(U(x,y,x),V(x,y,x))$ to $(x,y)$. Apply that identical sequence of inversions,
$F(x,y)$-conjugations, and row products directly to the unfilled pair
$(U(x,y,\mu x),V(x,y,\mu x))$ inside $F(x,y,\mu)$. Each elementary two-row move
changes the $2$-complex by a $2$-cell orientation reversal, attaching-map
basepath homotopy, or $2$-cell slide (with homotopy inverse given by the
inverse slide), preserving homotopy type. Because projection modulo
$\nc{\mu}_{F(x,y,\mu)}$ intertwines these moves, the resulting relators have
the form $x e_1$ and $y e_2$ with $e_1,e_2\in\nc{\mu}_{F(x,y,\mu)}$.

As in Asano, Marumoto and Yanagawa~\cite[Lemma~2.1]{AMY1981}, write $e_1^{-1}$ and $e_2^{-1}$ in $F(x,y,\mu)$ as products of signed conjugates
$(w_k\mu w_k^{-1})^{\epsilon_k}$ ($1\le k\le M$, $\epsilon_k\in\{\pm 1\}$,
$w_k\in F(x,y,\mu)$). Adjoin fresh generators $s_1,\ldots,s_M$ together with
defining relators $s_k(w_k\mu w_k^{-1})^{-1}$ by $M$ elementary $2$-complex
expansions. Homotoping $x e_1$ and $y e_2$ across the new defining $2$-cells
rewrites them as $x S_1(s_1,\ldots,s_M)^{-1}$ and $y S_2(s_1,\ldots,s_M)^{-1}$
where $S_1,S_2\in F(s_1,\ldots,s_M)$. Homotoping each $w_k(x,y,\mu)$ across
these two $2$-cells substitutes $x\mapsto S_1(s)$ and $y\mapsto S_2(s)$,
producing words $W_k(\mu,s_1,\ldots,s_M)$ omitting $x$ and $y$. Collapsing the
now-free $(1,2)$-cell pairs $(x,x S_1(s)^{-1})$ and $(y,y S_2(s)^{-1})$ leaves
the rooted star presentation
\begin{equation}\label{eq:star-L}
L=\bigl\langle \mu,s_1,\ldots,s_M \;\big|\;
s_k = W_k\,\mu\,W_k^{-1}\;\;(1\le k\le M)\bigr\rangle,
\end{equation}
where each $W_k=W_k(\mu,s_1,\ldots,s_M)$ omits $x$ and $y$, and whose
presentation $2$-complex $K_L$ is homotopy equivalent to $K_Q$, hence
aspherical by Lemma~\ref{lem:aspherical}, with the vertex generator $\mu$
corresponding to $\mu=m x^{-1}\in G(Q)$.

To realize $K_L$ geometrically in $B^4$, place an oriented $(M+1)$-component
unlink $U_0\sqcup U_1\sqcup\cdots\sqcup U_M\subset S^3$ bounding pairwise
disjoint smooth $2$-disks $\Delta_0,\Delta_1,\ldots,\Delta_M$ pushed radially
into $\operatorname{int}(B^4)$ as Morse minima. Fix a basepoint
$p_0\in S^3\setminus(U_0\cup\cdots\cup U_M)$ and standard stems identifying
$\pi_1(S^3\setminus(U_0\cup\cdots\cup U_M),p_0)\cong F(\mu,s_1,\ldots,s_M)$ via
the positive based meridians $\mu$ of $U_0$ and $s_k$ of $U_k$ ($1\le k\le M$).
For each $k$, choose an arc $\gamma_k$ from $U_k$ to a distinct interval
of $U_0$ with \emph{interior} in the unlink complement. Use small normal
push-offs of the endpoints and extend the root stem to the intervals using
parallel paths. With these stems the arc should spell $W_k$ from the leaf
to the root. This is achieved by inserting a based loop in a preliminary
path, since homotopy classes of paths with fixed endpoints form a torsor for the fundamental
group. By general position in dimension three, the $M$ arcs can be chosen embedded and pairwise
disjoint. Thicken each $\gamma_k$ into a narrow smooth band $B_k\subset S^3$
joining $U_k$ to $U_0$ with band orientation coherent with the boundary
orientations of $\Delta_k$ and $\Delta_0$. Because the star graph on
$\{\Delta_0,\ldots,\Delta_M\}$ is a tree, attaching the $M$ bands fuses the
$M+1$ disks into a single smooth oriented ribbon disk $(D,\partial D)\subset(B^4,S^3)$
with $M+1$ radial minima and $M$ radial saddles (and no maxima). Use successive
radial levels for the disks and bands and round the collars. The complement
has one $0$-handle and a $1$-handle for each minimum. Each saddle contributes
a $2$-handle whose attaching loop compares the leaf meridian with the root
meridian transported along the band. With the chosen stems the word is
$s_k^{-1}W_k\mu W_k^{-1}$, up to free homotopy and inversion. See the discussion
preceding Friedl and Teichner~\cite[Theorem~2.1]{FT2005} and compare
Howie~\cite[pp.~281--282]{How1985} for background. Passing to the associated
cell complex gives $B^4\setminus\nu(D)\simeq K_L\simeq K_Q$. This proves
asphericity and identifies the positive root meridian with $\mu$.
\end{proof}

Proposition~\ref{prop:ribbon-disk} completes the proof of Theorem~\ref{thm:main}.
The preprint of Bartholdi, Ionin, Kuzminskiy and Mikhailov~\cite[Corollary~B
and discussion on p.~1]{BIKM2026} also gives asphericity in much greater
generality. In the present case $K_Q$ is a connected subcomplex of the
contractible two-complex obtained by filling at $\mu$. Our direct argument
identifies the marked exterior and proves asphericity independently via
the rose mapping torus.

Notice that the ribbon disk construction gives finite band instructions from
$P$ without prescribing the classical knot type of $\partial D\subset S^3$ or
asserting that $B^4\setminus\nu(D)$ fibres over $S^1$. Fibred open-book
exteriors in dimension four arise instead from the closed $2$-sphere surgeries
of Proposition~\ref{prop:geom}.

\subsection{Changing the filling word on a specified Wirtinger presentation}\label{subsec:star}

\begin{corollary}[Specified deficiency-one Wirtinger stars]\label{cor:star}
Fix $n\ge 3$. From any unimodular $P=\langle x,y\mid p,q\rangle$, the algorithm
of Proposition~\ref{prop:ribbon-disk} produces an explicit deficiency-one
Wirtinger presentation $L$ of the form~\eqref{eq:star-L} and an explicit word
$\omega=\mu S_1(s_1,\ldots,s_M)$ in the generators of $L$ such that:
\begin{enumerate}
\item\label{itm:star-root} Filling $L$ at the root generator $\mu$ yields an
ordinarily Andrews--Curtis trivial presentation.
\item\label{itm:star-word} The word $\omega$ normally generates $G(L)\cong G(Q)$
if and only if $G(P)=1$, and the filled presentation $(L,\omega)$ is stably
Andrews--Curtis trivial if and only if $P$ is stably Andrews--Curtis trivial.
\end{enumerate}
The same conclusions hold after subdividing $L$ into a single-letter positive
labelled oriented tree presentation.
\end{corollary}

\begin{proof}
For~\eqref{itm:star-root}, retaining $\mu$ in $(L,\mu)$ and substituting
$\mu=1$ into each star relator $s_k(W_k\mu W_k^{-1})^{-1}$ by
Lemma~\ref{lem:donor} freely cancels $W_k\cdot 1\cdot W_k^{-1}=1$, reducing
$(L,\mu)$ by ordinary moves to $(s_1,\ldots,s_M,\mu)\ac(\mu,s_1,\ldots,s_M)$.

For~\eqref{itm:star-word}, track the third row $m$ alongside $(U,V)$ through
every step of Proposition~\ref{prop:ribbon-disk}. First observe that free-group
automorphisms preserve stable Andrews--Curtis triviality: any stable
trivialization of a tuple $A$ in $F_r$ can be reorganized by giving every
new generator a fresh name, introducing all $k$ additions at the start,
and keeping deleted pairs as unused isolated pairs. At the end the old
and surviving singleton rows list all letters up to permutation, so ordinary
row swaps give $(A,t_1,\ldots,t_k)\ac(z_1,\ldots,z_r,t_1,\ldots,t_k)$
in $F_{r+k}$; applying $\alpha*\id_{F_k}\in\Aut(F_{r+k})$ for any
$\alpha\in\Aut(F_r)$ transports the ordinary move path to
$(\alpha(z_1),\ldots,\alpha(z_r),t_1,\ldots,t_k)$, which is Nielsen equivalent
(hence ordinarily $\ac$-equivalent) to $(z_1,\ldots,z_r,t_1,\ldots,t_k)$.
Now apply $m\mapsto\mu x$ in $\Aut(F_3)$ to transform $(U,V,m)$ to
$(U(x,y,\mu x),V(x,y,\mu x),\mu x)$, perform the two-row ordinary moves on the
first two slots to reach $(x e_1,y e_2,\mu x)$, adjoin isolated pairs
$(s_1,\ldots,s_M)$, and apply the triangular automorphism
$s_k\mapsto s_k(w_k\mu w_k^{-1})^{-1}$ fixing $x,y,\mu$ (which leaves the first
three rows untouched because they omit $s_1,\ldots,s_M$). Ordinary donor moves
using the $s_k$-rows rewrite the first two rows as $x S_1(s)^{-1}$ and
$y S_2(s)^{-1}$, and ordinary donor moves using those two rows substitute
$x\mapsto S_1(s)$ and $y\mapsto S_2(s)$ into row $3$ (turning $\mu x$ into
$\omega=\mu S_1(s)$) and into rows $4,\ldots,M+3$ (producing the star relators
of $L$). Finally, the triangular automorphism $x\mapsto x S_1(s)$,
$y\mapsto y S_2(s)$ fixing $\mu,s_1,\ldots,s_M$ leaves $\omega$ and $L$
unchanged while turning rows $1$ and $2$ into the isolated letters $x,y$, whose
deletion leaves $(L,\omega)$ up to cyclic row permutation. Thus
$G(L,\omega)\cong G(U,V,m)\cong G(P)$, and $(L,\omega)$ is stably
Andrews--Curtis trivial if and only if $(U,V,m)$ is, hence if and only if $P$
is by Proposition~\ref{prop:ac-transfer}\eqref{itm:act-stab}.

To pass to single-letter positive conjugations, replace any empty conjugator
$W_k=1$ by the root letter $\mu$ (since $\mu\mu\mu^{-1}=\mu$) and subdivide any
nonempty reduced word $W_k$ from the inside out by adjoining intermediate
generators $t'=v t v^{-1}$ (for $v$ a positive letter) or $t=v t' v^{-1}$ (for
$t'=v^{-1}t v$). Each new defining row is an isolated-pair addition followed
by a triangular automorphism, up to row conjugation and inversion. Substitute
the new letter in the original relation by retained-row moves. For a negative
last letter reverse the final edge, again by inversion and conjugation of
the row. These operations preserve stable triviality in both directions.
The underlying graph remains a tree. Once a parent has become an isolated
letter, substituting it as $1$ in the edge relation leaves the child up to
conjugation and inversion. Thus the root filling still collapses by ordinary
moves, even if labels involve the child itself.
\end{proof}

\begin{remark}[Comparison with Hillman and Yoshikawa]\label{rem:hillman-yoshikawa}
Yoshikawa~\cite[pp.~633--635, condition~(4) and theorem]{Yos1982} considers a
finitely presented group with infinite cyclic abelianization and a normal
generator. His condition (4) asks for the existence of a deficiency-one
presentation whose filling at that generator is AC-equivalent to the empty
presentation. The theorem relates this condition to the existence of a
deficiency-one Wirtinger presentation. The additions there allow $t w^{-1}$
with $w$ in the old letters. For triviality the triangular change of basis
above accounts for this convention.
Hillman~\cite[\S5, Question~(4), pp.~4--5]{Hil2018}
asks whether any normal generator of a deficiency-one Wirtinger group can play
the role of a Wirtinger generator, and also phrases the question on a fixed
Wirtinger presentation $L$ as asking whether $(L,\omega)$ is stably
Andrews--Curtis trivial. Corollary~\ref{cor:star} shows that on the explicit
family of stars $(L,\omega)$ constructed here, the fixed-presentation question
already contains the entire rank-two stable Andrews--Curtis problem. Conversely,
Corollary~\ref{cor:star} does not deduce stable triviality of the particular
filled star $(L,\omega)$ from the mere existence of some unrelated Wirtinger
presentation of $G$, nor does it resolve Hillman's group question or module
realization question~\cite[\S5, Question~(1)]{Hil2018} (where one is free to
choose any lift of a prescribed homology matrix, whereas here the lift $\phi$
is fixed by the input).
\end{remark}

\subsection{Paired surgeries and four-dimensional open books}\label{subsec:surgeries}

Write $M_n=\#^n(S^1\times S^2)$ ($n\ge 3$) and let
$M_n^\circ=M_n\setminus\operatorname{int}(D^3)$ be the complement of an open
$3$-ball. For any balanced unimodular presentation $P=\langle x,y\mid p,q\rangle$,
let $W(P)$ denote an oriented smooth five-dimensional $2$-handlebody obtained
from $D^5$ by attaching two $1$-handles ($x,y$) and two framed $2$-handles
along smoothly embedded circles representing $p,q$ in $\partial(\natural^2(S^1\times D^4))$.

\begin{lemma}[Uniqueness and move invariance of five-dimensional thickenings]\label{lem:thick}
For any balanced unimodular presentation $P_0$ on $r\ge 1$ generators, the
oriented diffeomorphism type of an oriented smooth five-dimensional
$2$-handlebody $W(P_0)$ realizing $P_0$ is independent of the choice of
embedded attaching link and framings, and is preserved under ordinary
Andrews--Curtis moves and addition or deletion of isolated generator--relator
pairs. (Compare~\cite[Fact~2.2]{FGMW2010}.)
\end{lemma}

\begin{proof}
Let $W_1=\natural^r(S^1\times D^4)$, so $\partial W_1=\#^r(S^1\times S^3)$ is a
closed oriented $4$-manifold with $\pi_1(\partial W_1)\xrightarrow{\sim}\pi_1(W_1)\cong F_r$.
Any two smooth link embeddings $\bigsqcup_{i=1}^r S^1\hookrightarrow\partial W_1$
representing the same ordered tuple of free homotopy classes in $F_r$ are
smoothly ambiently isotopic in $\partial W_1$: in a generic smooth homotopy
$H\colon(\bigsqcup S^1)\times[0,1]\to\partial W_1$ relative to $\{0,1\}$,
failure of $\partial_\theta H(\theta,t)\in\R^4$ to be nonzero has codimension
$4$ over a $2$-dimensional parameter domain ($2<4$), and same-time double
points $(\theta_1,\theta_2,t)$ ($\theta_1\ne\theta_2$) form a $3$-dimensional
source mapping against the codimension-$4$ diagonal of $\partial W_1\times\partial W_1$
($3<4$), so $H$ perturbs to a smooth isotopy and extends by isotopy extension.

To show framing independence, fix an oriented trivialization
$\Phi\colon TW_1\xrightarrow{\sim} W_1\times\R^5$ (which exists because $W_1$
retracts onto a $1$-dimensional rose). For any oriented framed circle
$(C,\mathfrak{f})$ in $\partial W_1$, combining the unit tangent of $C$, the
oriented normal $3$-frame $\mathfrak{f}$ in $T(\partial W_1)|_C$, and the
outward normal of $\partial W_1$ produces via $\Phi$ a loop class
$\varepsilon(C,\mathfrak{f})\in\pi_1(\SO(5))\cong\Z/2\Z$ after retracting
$\GL_5^+(\R)$ to $\SO(5)$. This class is invariant under framed isotopy.
Because stabilization $\SO(3)\hookrightarrow\SO(5)$ induces an
isomorphism $\pi_1(\SO(3))\xrightarrow{\sim}\pi_1(\SO(5))\cong\Z/2\Z$, a fixed
oriented circle $C$ admits exactly two framing classes, distinguished by
$\varepsilon(C,\mathfrak{f})$. On the $j$-th $1$-handle $h^1_j=[0,1]\times D^4$
of $W_1$, choose a smooth loop $\alpha\colon[0,1]\to\SO(4)$ equal to $I_4$ near
$\{0,1\}$ representing the nontrivial element of $\pi_1(\SO(4))\cong\Z/2\Z$,
and define an orientation-preserving self-diffeomorphism $T_j\colon W_1\to W_1$
supported in $h^1_j$ by $T_j(s,v)=(s,\alpha(s)v)$. Then $(T_j)_*=\id_{F_r}$, so
$T_j(C_i)$ is smoothly isotopic back to $C_i$. Along the closed core loop
$\gamma_k$ of $h^1_k$, $T_j$ is the identity map pointwise; for $k\ne j$,
$\mathrm{d}T_j|_{\gamma_k}=\id$, whereas along $\gamma_j$ (at $v=0$) we have
$\mathrm{d}T_j(s,0)=\operatorname{diag}(1,\alpha(s))\in\SO(5)$, which has
nontrivial class in $\pi_1(\SO(5))$. Indeed the loop is constant off the
handle interval. A change of coordinates along that interval conjugates it
by a path, which can be contracted to a constant path since the conjugated
loop is the identity near both ends. In the trivialization $\Phi$ the
derivative defines a map $W_1\to\GL_5^+(\R)$. Its induced homomorphism on
$\pi_1$ thus reads the $j$-th exponent modulo two. Pushing forward the whole
frame multiplies by this derivative, up to homotopy since outward transverse
vectors and choices of orthogonal projection do not affect the class.
Consequently $T_j$ adds
$E_{i,j}\bmod 2$ to $\varepsilon(C_i,\mathfrak{f}_i)$, where $E=(E_{i,j})$ is
the abelianized exponent matrix of $P_0$. Since $P_0$ is unimodular,
$\det E=\pm 1\equiv 1\pmod 2$, so the columns of $E\bmod 2$ span $(\Z/2\Z)^r$
and compositions of the twists $T_1,\ldots,T_r$ absorb every framing difference.

Finally, row inversion reverses a $2$-handle core orientation (paired with a
reflection in $D^3$), conjugation is link isotopy plus framing absorption,
right multiplication $r_i\mapsto r_i r_k$ ($i\ne k$) is a $2$-handle slide of
$h^2_i$ over $h^2_k$ along a band in $\partial W_1$ plus framing absorption,
and an isolated pair $(t,t)$ is a standard cancelling $(1,2)$-handle pair on
$W(P_0)$ preserving unimodularity.
\end{proof}

\begin{proposition}[Paired bundle surgeries and open books]\label{prop:geom}
Fix $n\ge 3$ and let $Q=\langle x,y,m\mid U,V\rangle$ and $\mu=m x^{-1}$ be
constructed from a unimodular $P=\langle x,y\mid p,q\rangle$ as in
Theorem~\ref{thm:main}. There exist a smooth oriented $M_n$-bundle
$\partial Y\to S^1$ with fundamental group $G=G(Q)$ and two smooth embedded
sections $\sigma_m,\sigma_\mu\colon S^1\hookrightarrow\partial Y$ representing
$m$ and $\mu$ in $G$ such that framed four-dimensional surgery on $\partial Y$
along $\sigma_m$ or $\sigma_\mu$ (for either choice of framing) produces a
closed smooth integral homology $4$-sphere $X_m$ or $X_\mu$ admitting an open
book decomposition with page $M_n^\circ$ and binding $S^2$ whose binding
exteriors have marked groups $(G,m)$ and $(G,\mu)$, respectively, and
\begin{equation}\label{eq:paired-manifolds}
X_\mu\cong_{\diff} S^4,\qquad
X_m\cong_{\diff}\partial W(P),\qquad
\pi_1(X_m)\cong G(P).
\end{equation}
In particular, $X_m$ is homeomorphic to $S^4$ if and only if $m$ normally
generates $G$ (equivalently $G(P)=1$), and stable Andrews--Curtis triviality of
$P$ suffices for $X_m$ to be diffeomorphic to $S^4$.
\end{proposition}

\begin{proof}
Let $V_n=\natural^n(S^1\times D^3)$ be the oriented four-dimensional
$1$-handlebody with $\partial V_n=M_n$, and fix a closed $3$-ball
$B_0\subset M_n$ containing the basepoint $p_0\in\operatorname{int}(B_0)$.
Factor $\phi\in\Aut(F_n)$ into elementary Nielsen generators; each basis
permutation, generator inversion (reversing the $1$-handle interval together
with one transverse $D^3$ coordinate and ambiently permuting its two attaching
$3$-balls in $S^3\setminus B_0$), and generator right multiplication (sliding the outgoing foot of one
$1$-handle once along a based representative of the other generator,
choosing the direction to append it) is realized by an orientation-preserving diffeomorphism of $V_n$
fixing $B_0$ pointwise (for instance via a corner-rounded product of a
three-dimensional handlebody with $[-1,1]$). Indeed one can remove the handle being slid, drag its attaching
ball along the loop in the remaining boundary away from $B_0$, and extend
the resulting isotopy over a collar. Return the ball with its original
parametrization before reattaching the handle. The other based generators
are unchanged in the remaining handlebody, and the return stem of the
chosen generator acquires the desired loop. Their composition gives an
orientation-preserving diffeomorphism $f\colon V_n\to V_n$ with
$f|_{B_0}=\id_{B_0}$ and $f_*=\phi$ on $\pi_1(V_n,p_0)=F_n$.

Form the smooth oriented five-dimensional mapping torus
\[
\begin{gathered}
Y=(V_n\times[0,1])\big/\bigl((f(z),1)\sim(z,0)\bigr),\\
\partial Y=(M_n\times[0,1])\big/\bigl((f(z),1)\sim(z,0)\bigr),
\end{gathered}
\]
with basepoint $\bar{p}_0=[(p_0,0)]=[(p_0,1)]$ and oriented constant section
$\sigma_m(t)=[(p_0,t)]$ ($t$ from $0$ to $1$). For any loop $u$ in
$V_n\times\{0\}$ based at $p_0$, the square $(s,\tau)\mapsto[(f(u(s)),\tau)]$
($s,\tau\in[0,1]$) gives $\phi([u])\cdot[\sigma_m]=[\sigma_m]\cdot[u]$ in
$\pi_1(Y,\bar{p}_0)$ (concatenating paths in traversal order), i.e.,
$m[u]m^{-1}=\phi([u])$ with $m=[\sigma_m]$. Split $S^1$ into two arcs.
Thickening a fibre over one arc gives a $0$-handle and $n$ $1$-handles.
Over the other arc each fibre handle gives a handle relative to the two
ends, of index one higher. The fibre $0$-handle adds the stable letter $m$
using the fixed basepoint. The $n$ fibre $1$-handles give $2$-handles whose
attaching paths run along the corresponding cores at the two ends, with
the gluing map applied at one end. The square above gives the words
$m w m^{-1}\phi(w)^{-1}$ up to orientation and conjugacy. Compare the
lower-dimensional product construction in Cha and Kim~\cite[\S3.2]{CK2024}.
Dual handle indices are $\ge 3$, so
$\pi_1(\partial Y)\xrightarrow{\sim}\pi_1(Y)\cong G$.

To realize $\mu=m x^{-1}=a^{-1}m$ (where $a=x_1=\phi(x)$) as a smooth section,
choose a smooth loop $\gamma\colon[0,1]\to M_n$ based at $p_0$ representing
$a^{-1}\in\pi_1(M_n,p_0)\cong F_n$ with $\gamma(t)=p_0$ for $t$ near $0$ and on
$[1/2,1]$, and define the smooth graph section
$\sigma_\mu(t)=[(\gamma(t),t)]\subset\partial Y$. The homotopy compressing the
time coordinate of $[0,1/2]$ to $t=0$ while stretching $[1/2,1]$ onto $[0,1]$
along $p_0$ deforms $\sigma_\mu$ rel $\bar{p}_0$ to the concatenation
$a^{-1}\cdot m=m x^{-1}=\mu$ in $\pi_1(\partial Y,\bar{p}_0)$.

For either section $\sigma\in\{\sigma_m,\sigma_\mu\}$, the normal bundle
$\nu_{\partial Y}(\sigma)$ is the oriented vertical tangent $3$-plane bundle of
$\partial Y\to S^1$ along $\sigma$, hence trivial with two framing classes.
Either framing parametrizes a fiberwise $3$-ball tubular neighbourhood
$\nu(\sigma)\cong S^1\times D^3\subset\partial Y$. Attaching one
five-dimensional $2$-handle $h^2_\sigma=D^2\times D^3$ to $Y$ along
$\nu(\sigma)$ produces a smooth five-dimensional $2$-handlebody $W_\sigma=Y\cup h^2_\sigma$
whose boundary
\[
X_\sigma=\partial W_\sigma
=\bigl(\partial Y\setminus\operatorname{int}(\nu(\sigma))\bigr)\cup_{S^1\times S^2}(D^2\times S^2)
\]
is equipped with an open book decomposition of binding $B_\sigma=\{0\}\times S^2$
and page $M_n^\circ$. Indeed the punctured bundle has a product collar
trivialized by the chosen framing. Its projection extends over
$(D^2\setminus\{0\})\times S^2$ by angular projection, as in the construction
preceding \cite[Definition~2.1]{CK2024}. Puncturing $M_n$ at a ball preserves
$\pi_1$ by Seifert--van Kampen. The homotopy exact sequences over the same
base circle now give the isomorphism on bundle groups. Thus
$X_\sigma\setminus B_\sigma\simeq\partial Y\setminus\operatorname{int}(\nu(\sigma))$
has fundamental group canonically isomorphic to $\pi_1(\partial Y)\cong G$,
sending the meridian circle $\partial D^2\times\{q_0\}$ (a parallel pushoff of
$\sigma$ in $S^1\times S^2$, independent of the framing because $\pi_1(S^2)=1$)
to $[\sigma]\in\{m,\mu\}$. Use a short radial stem from the old basepoint to
the parallel, and orient the binding so increasing base time is positive.

To read the handle presentation, isotope the new attaching circle off
the belt $2$-spheres of the earlier $2$-handles. This is possible since
$1+2<4$. In each surgery region $D^2\times S^2$ the complement of its belt
sphere is a collar of $S^1\times S^2$ up to its open end. Push the framed
circle back along these collars, shrinking the tube if needed. It can now
be attached with the earlier link in the boundary of the $0$- and
$1$-handles. Its word represents the prescribed section modulo the earlier
rows. Products of conjugates of those rows, implemented by slides, change
the word to $m$ or $m x^{-1}$. The augmented exponent matrix is unimodular
already before the slides, since its first $n$ rows have fibre block
$I-\phi_*$ up to transpose and sign, with zero $m$-column, and the new
row has $m$-exponent one. Thus Lemma~\ref{lem:thick} absorbs all framing
choices. The $2$-dimensional handle complex makes $W_\sigma$ acyclic,
so duality gives an integral homology $4$-sphere boundary $X_\sigma$ with
$\pi_1(X_\sigma)\xrightarrow{\sim}\pi_1(W_\sigma)$ (dual handle indices $\ge 3$).
Use the row $y_1=b$ to replace $b$ in the last fibre equation by $y_1$.
In increasing order turn the shift equations into
$x_k^{-1}m^k x_0 m^{-k}$ by substituting the preceding definitions, then
substitute these definitions in all other rows by retained-row slides. By the link isotopy
argument of Lemma~\ref{lem:thick}, each defining circle $x_k^{-1}m^k x_0 m^{-k}$
then traverses the $1$-handle $x_k$ once transversely while all remaining
attaching circles are disjoint from $x_k$ and from that circle, so the $n-2$
defining pairs cancel smoothly to leave a five-dimensional $2$-handlebody with
presentation $(U,V,m)$ for $W_{\sigma_m}$ and $(U,V,\mu)$ for $W_{\sigma_\mu}$.
By Theorem~\ref{thm:main}\eqref{itm:main-paths} and Lemma~\ref{lem:thick},
$W_{\sigma_\mu}\cong_{\diff} W(x,y,m)\cong_{\diff} D^5$, giving
$X_\mu\cong_{\diff} S^4$, while $W_{\sigma_m}\cong_{\diff} W(p,q,m)\cong_{\diff} W(P)$,
giving $X_m\cong_{\diff}\partial W(P)$ and $\pi_1(X_m)\cong G(P)$. When
$G(P)=1$, $X_m$ is a simply connected integral homology $4$-sphere, hence a
homotopy $4$-sphere by Hurewicz and Whitehead and homeomorphic to $S^4$ by
Freedman's theorem~\cite[Theorem~1.6]{Fre1982}; conversely
$X_m\cong_{\topcat} S^4$ implies $G(P)\cong\pi_1(X_m)=1$. If $P$ is stably
Andrews--Curtis trivial, Lemma~\ref{lem:thick} yields $W(P)\cong_{\diff} D^5$
and hence $X_m\cong_{\diff} S^4$.
\end{proof}

\begin{corollary}[Open books on doubles of contractible four-dimensional $2$-handlebodies]\label{cor:double}
Let $Z$ be any smooth compact contractible $4$-manifold built with one
$0$-handle, two $1$-handles, and two $2$-handles. Then for every integer
$n\ge 3$, the smooth double $\partial(Z\times[0,1])=Z\cup_{\partial Z}(-Z)$
admits the open book decomposition $X_m$ of Proposition~\ref{prop:geom} with
page $M_n^\circ$, binding $S^2$, hyperbolic binding-exterior group
$F_n\rtimes_\phi\Z$, and smoothly standard companion surgery
$X_\mu\cong_{\diff} S^4$.
\end{corollary}

\begin{proof}
The handle decomposition of $Z$ gives a balanced unimodular presentation
$P=\langle x,y\mid p,q\rangle$ of the trivial group ($H_1(Z;\Z)=H_2(Z;\Z)=0$),
and $Z\times[0,1]$ is an oriented five-dimensional $2$-handlebody realizing
$P$. By Lemma~\ref{lem:thick} and Proposition~\ref{prop:geom},
$\partial(Z\times[0,1])\cong_{\diff}\partial W(P)\cong_{\diff} X_m$ for every
$n\ge 3$.
\end{proof}

\begin{remark}[Non-reliance on geometric knot monodromies and finite input encoding]\label{rem:open-book-notes}
Cha and Kim~\cite[Definition~2.2 and Theorem~A]{CK2024} prove smooth
standardness for Calegari open books whose monodromy comes from a fibred knot
in $S^3$; here $[\phi]\in\Out(F_n)$ is non-geometric (atoroidal by
Lemma~\ref{lem:spectral}), so standardness of the companion $X_\mu$ rests
instead on the explicit five-dimensional handle reduction above, and smooth
standardness of $X_m$ for general contractible $Z$ does not follow from this argument. Moreover, for
each fixed $n\ge 3$, fixing piecewise-linear or smooth local models of the
finitely many elementary Nielsen handle moves on $V_n$ once and factoring
$\phi$ into Nielsen generators by enumeration encodes the bundle $\partial Y$,
both sections, and the open-book surgery $X_m$ by finite combinatorial
instructions computed effectively from $P$.
\end{remark}

\section{Conditional decision results and one varying basis image}\label{sec:decision}

We separate the reduction mechanism of Sections~\ref{sec:construction}--\ref{sec:geometry}
from the external undecidability source. For the unrestricted problems on
complexes and triangulated $4$-manifolds see~\cite[Corollaries~C and E]{MV2026}.
Here the reductions additionally give paired fillings and the indicated
open books. A promise decision algorithm is required to halt and answer
correctly on the promised inputs, and may receive simultaneously $Q$, the ordered basis of
$F_n$, both words $m$ and $\mu$, $\phi$ and $\phi^{-1}$, the ordinary
trivialization tape for $(U,V,\mu)$, the ribbon star $L$ and band words, the
faithful matrices $X,Y,M\in\SL_d(\Z)$, and the finite open-book instructions
for $X_m$ and $X_\mu$, all of which are effectively computable from $P$.

\begin{corollary}[Undecidability of paired fillings, recognition, and conjugate width]\label{cor:conditional}
Assume Theorem~B of MacManus and Vankov~\cite{MV2026}, asserting the existence
of an Adian--Rabin family of balanced two-generator, two-relator presentations
for which group triviality is undecidable. Then for every fixed $n\ge 3$ and
every fixed $j\ge 2$, the following decision problems are undecidable on the
corresponding family of Theorem~\ref{thm:main}:
\begin{enumerate}
\item\label{itm:cond-ng} Does $m$ normally generate $G(Q)$? Equivalently, does
$x\in\nc{m}_{G(Q)}$, or does $\mu\in\nc{m}_{G(Q)}$? (This remains undecidable
given only the faithful integral matrices $X,Y,M\in\SL_d(\Z)$ of varying
dimension $d$, asking whether $M$ normally generates $\langle X,Y,M\rangle$.)
\item\label{itm:cond-cw} Is the presentation $2$-complex $K_{(U,V,m)}$
contractible?
\item\label{itm:cond-top} Is the smooth open book $X_m$ of
Proposition~\ref{prop:geom} (given by its finite construction instructions)
homeomorphic to $S^4$? Equivalently, does there exist a locally flat $2$-sphere
in $S^4$ admitting an open product tubular neighbourhood
$\iota\colon S^2\times\operatorname{int}(D^2)\hookrightarrow S^4$ whose
zero-section complement has marked group $(G(Q),m)$?
\end{enumerate}
Furthermore, under the same assumption, no total computable function of the supplied
input bounds, across all positive instances ($G(m)=1$), the minimum integer
$\ell\ge 0$ for which $x=\prod_{i=1}^\ell g_i m^{\epsilon_i} g_i^{-1}$ in
$G(Q)$ with $g_i\in G(Q)$ and $\epsilon_i\in\{\pm 1\}$.
\end{corollary}

\begin{proof}
Given any two-generator, two-relator presentation $P=\langle x,y\mid p,q\rangle$,
compute $\det E(p,q)$ by abelianization; if $\det E(p,q)\ne\pm 1$, then
$G(P)_{\ab}\ne 0$ and $G(P)\ne 1$ is rejected immediately. On unimodular
inputs, apply Theorem~\ref{thm:main}. In $G(m)\cong G(R,T)$, killing $x$ forces
$R(1,y)=y^{-1}=1$ because $[R]_{\ab}=(1,-1)$, hence kills $y$ and the whole
quotient $G(m)$; since $\mu=m x^{-1}$, we have
$G(m)=1\iff x\in\nc{m}_{G(Q)}\iff\mu\in\nc{m}_{G(Q)}$, proving~\eqref{itm:cond-ng}
(and the matrix formulation follows by forgetting the extra data).
Item~\eqref{itm:cond-cw} follows from Lemma~\ref{lem:aspherical}, and the first
statement of~\eqref{itm:cond-top} follows from Proposition~\ref{prop:geom}. For
the locally flat meridian reformulation in~\eqref{itm:cond-top}, if
$X_m\cong_{\topcat} S^4$, any homeomorphism $X_m\xrightarrow{\sim} S^4$
transports the open neighbourhood $\operatorname{int}(D^2)\times S^2$ of the binding $B_m\subset X_m$
with its marked exterior group $(G(Q),m)$ into $S^4$; conversely, covering
$S^4$ by $S^4\setminus\iota(S^2\times\{0\})$ and $\iota(S^2\times\operatorname{int}(D^2))$
along $\iota(S^2\times(\operatorname{int}(D^2)\setminus\{0\}))\simeq S^2\times S^1$
gives $1=\pi_1(S^4)\cong G(Q)/\nc{m}_{G(Q)}$ by Seifert--van Kampen.

Finally, suppose a computable bound $B$ existed on the conjugate length $\ell$
on positive instances. For each $0\le\ell\le B$ and each sign tuple
$(\epsilon_1,\ldots,\epsilon_\ell)\in\{\pm 1\}^\ell$, the equation
$x=\prod_{i=1}^\ell g_i m^{\epsilon_i} g_i^{-1}$ in variables $g_1,\ldots,g_\ell$
with constants $x,m\in G(Q)$ is a finite equation system over a group promised
to be word-hyperbolic with explicit presentation $Q$. The uniform algorithm of
Dahmani and Guirardel~\cite[Theorem~1, proved in~\S9]{DG2010} takes $Q$ and
each equation as input and decides solvability in $G(Q)$ (without requiring any
bound on the word lengths of $g_i$), which would decide $x\in\nc{m}_{G(Q)}$.
\end{proof}

\subsection{Restricting variation to a single basis image}\label{subsec:trans}

Using the free basis $(u,c)=(y^{-1}x,x^{-1}y^2)$ of $F=F(x,y)$ from~\eqref{eq:uc-def},
fix once and for all the word and one-relator quotient
\begin{equation}\label{eq:fixed-R}
R_0=c^{-3} u^{488} c^3 u^{-487}\in F,\qquad
\Gamma=F/\nc{R_0}_F,\qquad
\pi\colon F\twoheadrightarrow\Gamma.
\end{equation}

\begin{definition}[Finite-residual normal-generation hypothesis $\mathbf{H}$]\label{def:hyp-H}
Hypothesis~$\mathbf{H}$ asserts that there is no algorithm which, given a word
$S\in F$ promised to satisfy $\pi(c^{-1}S)\in\calR(\Gamma)$, decides whether
$\pi(S)$ normally generates $\Gamma$ (equivalently, whether
$\langle u,c\mid R_0,S\rangle$ presents the trivial group).
\end{definition}

\begin{theorem}[Undecidability with one varying basis image]\label{thm:trans}
Fix $n\ge 3$, put $D_0=d R_0$, and fix one lift $T_0$ of $S_0=c$ by
Lemma~\ref{lem:lift} at depth $2$. Write $\phi_0,U_0,V_0$ for the data
obtained from $(R_0,T_0)$. Both reference fillings $(U_0,V_0,m)$ and
$(U_0,V_0,\mu)$ are ordinarily Andrews--Curtis trivial. Let $j\ge 2$ be any
integer and let $N\lhd F(x,y)$ be any finite-index normal subgroup specified as
the kernel of an explicit homomorphism to a finite group. Under
Hypothesis~$\mathbf{H}$, all decision problems of
Corollary~\ref{cor:conditional} remain undecidable on the promised outputs
constructed below from the words $S$ in Definition~\ref{def:hyp-H}. We use
the presentation formulas at depth two with $U=U_0$, $T=T_0w$ and
$\pi(w)=\pi(c^{-1}S)$. The monodromies have the form
\begin{equation}\label{eq:transvection}
\phi=\phi_0\circ\tau_w,\qquad
\tau_w(x_{n-2})=x_{n-2}\,w(x,y),\qquad
w\in\nc{D_0}_F\cap\gamma_j F\cap N,
\end{equation}
where $\tau_w\in\Aut(F_n)$ fixes every basis generator of
$(y,x_0,x_1,\ldots,x_{n-2})$ other than $x_{n-2}$. Thus $\phi$ and
$\phi_0$ agree on $F_n/\gamma_j F_n$. For each finite list of finite
characteristic quotients prescribed in advance, the construction can also
ensure agreement on that list by shrinking $N$ before choosing $w$.
On every promised output, including negative instances, the image of $m$
normally generates every finite quotient of $G(Q)$, while some finite
quotient distinguishes $m$ from $\mu$.
\end{theorem}

\begin{proof}
At $S_0=c$, Lemma~\ref{lem:lift} gives a fixed word $T_0\in F$ with
$T_0\equiv c\pmod{\nc{R_0}_F}$, $T_0\equiv h\pmod{\nc{D_0}_F}$, and
$[T_0]_{\ab}=(-1,2)$, defining $\phi_0$ and $(U_0,V_0)$ via~\eqref{eq:bz}
and~\eqref{eq:UV}. Note that $\phi_0$ is independent of $j$ and $N$. By
Proposition~\ref{prop:two-paths}, $(U_0,V_0,\mu)\ac(x,y,m)$ and
$(U_0,V_0,m)\ac(R_0,c,m)$; in $(R_0,c)=(c^{-3}u^{488}c^3 u^{-487},c)$,
retaining $c$ erases $c^{\pm 3}$ to give the free basis $(u,c)\ac(x,y)$, so
$(U_0,V_0,m)\ac(x,y,m)$ as well.

Now let $S\in F$ satisfy the promise $\pi(c^{-1}S)\in\calR(\Gamma)$. In
$\Gamma_{\ab}\cong(\Z u\oplus\Z c)/\Z[R_0]=\Z c$ (since $R_0$ has
$(u,c)$-exponents $(1,0)$), agreement of $\pi(S)$ with $\pi(c)$ in every finite
cyclic quotient $\Z/k\Z$ forces the $c$-exponent of $S$ in $(u,c)$-coordinates
to equal $1$. Multiplying $S$ on the left by $R_0^{-q}$, where $q$ is the
$u$-exponent of $S$, leaves $\pi(S)\in\Gamma$ unchanged and makes
$[S]_{\ab}=[c]_{\ab}=(-1,2)$. By Lemma~\ref{lem:lift},
$\calR(\Gamma)\subseteq\pi(\nc{D_0}_F\cap\gamma_j F\cap N)$, so dovetailing
free-group witnesses together with finite-quotient evaluation for $w\in N$
effectively finds $w\in\nc{D_0}_F\cap\gamma_j F\cap N$ with
$\pi(w)=\pi(c^{-1}S)$. Setting $T=T_0 w$ yields $T\equiv S\pmod{\nc{R_0}_F}$,
$T\equiv h\pmod{\nc{D_0}_F}$, and $[T]_{\ab}=[T_0]_{\ab}=(-1,2)$.

In~\eqref{eq:bz}, $b=x a^{-1}y R_0(a,y)=\phi_0(y)$ and $\phi_0(x)=a$ are
unchanged (so $U=U_0$ is fixed), while
\[
z=a b^{-1}y\,T_0(a,b)\,w(a,b)=\phi_0(x_{n-2})\,\phi_0(w(x,y))
=(\phi_0\circ\tau_w)(x_{n-2}).
\]
Because $n\ge 3$, $x_{n-2}$ is distinct from both $y$ and $x=x_0$ (at $n=3$,
$x_{n-2}=x_1=a$), so $\tau_w$ fixes $x$ and $y$, has inverse $\tau_{w^{-1}}$,
and satisfies $\phi=\phi_0\circ\tau_w$. For any finite list of finite-index
characteristic subgroups $C_1,\ldots,C_r\lhd F_n$, choosing
$N$ smaller by intersecting it with $F(x,y)\cap C_1\cap\cdots\cap C_r$
ensures $w\in\gamma_j F_n\cap\bigcap_i C_i$. Use the product of the given
finite quotient maps restricted to $F(x,y)$. Thus $\tau_w$ acts trivially
on $F_n/\gamma_j F_n$ and each $F_n/C_i$. Since
$G(m)\cong\Gamma/\nc{\pi(S)}_\Gamma$, the reductions in the proof of
Corollary~\ref{cor:conditional} would turn any such decider into a decider
for $\mathbf{H}$ on its promise. The search for $w$ needs to halt only
there. With the specific encoding of Proposition~\ref{prop:mv-to-H} the
outputs already form an effectively enumerable hard family.
Finally, for any finite quotient $Q_{\mathrm{fin}}$
of $G(Q)$, the further quotient $Q_{\mathrm{fin}}/\nc{\bar{m}}$ is a finite
quotient of $G(m)\cong\Gamma/\nc{\pi(S)}_\Gamma$; in any finite quotient of
$\Gamma$, $\pi(c^{-1}S)\in\calR(\Gamma)$ maps to $1$, so $\pi(S)=1$ forces
$\bar{c}=1$ and then $\bar{u}^{488}=\bar{u}^{487}$ forces $\bar{u}=1$, making
$Q_{\mathrm{fin}}/\nc{\bar{m}}=1$. By contrast, $m^{-1}\mu=x^{-1}\ne 1$ in the
residually finite ($\Z$-linear) group $G(Q)$, so $m$ and $\mu$ have distinct
images in a suitable finite quotient of $G(Q)$.
\end{proof}

\subsection{Derivation of Hypothesis \texorpdfstring{$\mathbf{H}$}{H} and limits of the reductions}\label{subsec:mv-source}

\begin{proposition}[Conditional verification of Hypothesis~$\mathbf{H}$ from MacManus--Vankov]\label{prop:mv-to-H}
Assume the effective encoding and triviality equivalence in the proof of
Theorem~B of MacManus and Vankov~\cite{MV2026}, using their Construction~6.3
and Definition~7.6. Then Hypothesis~$\mathbf{H}$ holds.
\end{proposition}

\begin{proof}
In~\cite[Definition~7.6 and~\S7.2, Proof of Theorem~B]{MV2026} (with prime
$p=487$ and our letter $u$ in place of their $a$), a finitely presented group
with undecidable word problem is fixed, and each input word produces an
effectively computed commutator word $W_*\in F(u,b)'$ such that the balanced
presentation $\mathcal{P}(W_*)=\langle u,c\mid (u^{488})^{c^3}=u^{487},\;
(W_*(u,c^3)c)^2=c^3\rangle$ defines the trivial group if and only if the input
word vanishes. Using their convention $g^h=h^{-1}g h$~\cite[Remark~7.2]{MV2026},
the first relator is $R_0=c^{-3}u^{488}c^3 u^{-487}$ of~\eqref{eq:fixed-R} and
the second may be written $S=c^3(W_*(u,c^3)c)^{-2}$, so
$\mathcal{P}(W_*)\cong\Gamma/\nc{\pi(S)}_\Gamma$.

To verify that $\pi(c^{-1}S)\in\calR(\Gamma)$ for every such $W_*$, let
$\psi\colon\Gamma\to Q_{\mathrm{fin}}$ be any homomorphism to a finite group,
and put $\bar{u}=\psi(\pi(u))$, $\bar{c}=\psi(\pi(c))$, and $\bar{b}=\bar{c}^3$.
From $\bar{b}^{-1}\bar{u}^{488}\bar{b}=\bar{u}^{487}$, the conjugate elements
$\bar{u}^{488}$ and $\bar{u}^{487}$ have equal finite order $N$ in
$Q_{\mathrm{fin}}$, whence $\bar{u}^N=\bar{u}^{488N}(\bar{u}^{487N})^{-1}=1$.
Thus $\langle\bar{u}^{488}\rangle=\langle\bar{u}\rangle$ has order coprime to
$488$, and $\bar{b}^{-1}\bar{u}^{488}\bar{b}=\bar{u}^{487}\in\langle\bar{u}\rangle$
implies that conjugation by $\bar{b}$ maps $\langle\bar{u}\rangle$ into itself.
In~\cite[Construction~6.3]{MV2026}, $k=(487+1)/4=122$, $Y=(u^{122})^b$.
Write their commutator as $[u^{-1},Y^{-1}]$ in our convention, as seen from
the identity $g=t^{-1}s_g^{-1}t s_g$ in the proof of their Theorem~6.2.
Then
\[
W_*(u,b)=[u^{-1},Y^{-1}]^b\Bigl(U(u,u^{Y^2})\,(U^{-1}W_2)(u^Y,u^{Y^3})\Bigr)^{-1},
\]
where $U,W_2\in F(x,y)'$. In $Q_{\mathrm{fin}}$, $\bar{Y}=\bar{b}^{-1}\bar{u}^{122}\bar{b}\in\langle\bar{u}\rangle$
commutes with $\bar{u}$, so $[\bar{u}^{-1},\bar{Y}^{-1}]=1$ and
$\bar{u}^{\bar{Y}^r}=\bar{u}$ for all $r\in\Z$. Evaluating the commutator words
$U$ and $U^{-1}W_2$ on $(\bar{u},\bar{u})$ lands in the derived subgroup of the
cyclic group $\langle\bar{u}\rangle$, hence gives $1$. Therefore
$\psi(\pi(W_*(u,c^3)))=1$ and
$\psi(\pi(S))=\bar{c}^3\bar{c}^{-2}=\bar{c}=\psi(\pi(c))$ in every finite
quotient of $\Gamma$. Hence all encoded inputs satisfy the promise.
A decider on these inputs would decide the original word problem.
\end{proof}

\begin{remark}[Scope boundaries and withheld questions]\label{rem:limits}
Proposition~\ref{prop:mv-to-H} checks the finite-residual promise on the output
of~\cite[Construction~6.3]{MV2026} without re-proving the underlying word
encoding of~\cite{MV2026}. Notice carefully how Theorem~\ref{thm:trans} differs
from the fixed one-relator setting of $\Gamma$: in $\Gamma$, promised words
have the \emph{same image} as $c$ in every finite quotient, whereas here
$\Gamma$ is only an intermediate quotient, the ambient groups
$G(Q)=F_n\rtimes_\phi\Z$ are word-hyperbolic and vary with the input, and $m$
and $\mu$ are separated in finite quotients even though both normally generate
every finite quotient of $G(Q)$. Furthermore, Corollary~D of~\cite{MV2026}
rules out a recursive upper bound on move counts for trivial balanced rank-two
presentations, but triviality of $G(m)$ provides no Andrews--Curtis move path:
accordingly, we claim no undecidability result for ordinary or stable
Andrews--Curtis triviality, no undecidability in a single fixed hyperbolic
group or fixed matrix dimension $d$, and no smooth $S^4$ recognition result.
\end{remark}

\section{Verification and reproducibility}\label{sec:checks}

The arguments in Sections~\ref{sec:construction}--\ref{sec:decision} and
Appendices~\ref{app:old}--\ref{app:pieces} are mathematical proofs, subject
to the indicated external hypotheses. Table~\ref{tab:controls} summarizes
supplemental Python tests. For direct normalization we used floor division
on the $x$-column and tried both retaining the words and cyclically reducing
after row stages. We minimized $(|R|+1)(1+\text{swap count})$, preferring
the first on ties. To factor $h(S')^{-1}$, read from the left, maintaining
a reduced $x$-power followed by a reduced $y$-power. Move each incoming
$x^{\pm 1}$ left across the latter one letter at a time. For a rotated
commutator $BA$ of $AB=d^{\pm1}$ record the conjugator $A^{-1}$ after
the current prefix. We replayed both directed triple paths using independent
reduction code, counting conjugation by a word as one move.

\begin{table}[htbp]
\centering
\caption{Summary of supplemental finite sanity checks on the explicit formulas.}\label{tab:controls}
{\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.30\textwidth}@{}}
\toprule
Test suite & Inputs tested & Parameters & Verified assertion \\
\midrule
Main construction & $574$ benchmark + $10$ controls & $n=3,4$ ($j=2$) & Factored $\phi^{-1}\circ\phi=\id$, $\phi_*$, $m=1$ and $m=x$ \\
Ordinary AC tapes & \texttt{basis}, $P_1$, $\mathrm{AK}(2)$, $\mathrm{AK}(3)$, \texttt{ac-00742}, Ex.~\ref{ex:negative} & $n=3,4$ & Dual replay of $(U,V,m)$ and $(U,V,\mu)$ \\
Literal inverse words & \texttt{basis}, $P_1$, $\mathrm{AK}(2)$, $\mathrm{AK}(3)$ & $n=3,4$ & Unfactored free reduction of $\phi\circ\psi$, $\psi\circ\phi$ \\
Negative \& nonunimodular & Ex.~\ref{ex:negative}; $\langle x,y\mid x^2,y\rangle$ & $A_5$; $\det=2$ & $m\mapsto 1\ne\mu$ in $A_5$; $\det=2$ rejected \\
Deep lower-central lifts & $R=Yx$, iterated brackets of $D$ & $n=3$, $j=2,\ldots,6$ & Magnus agreement through degree $j-1$ \\
Older rank-four action & $574$ benchmark + $10$ controls; \texttt{basis} & $n=4$ (App.~\ref{app:old}) & Blocks, specializations, $\phi_{\mathrm{old}}^2([x,a])=[x,a]$ \\
Variable-rank $C'(1/\lambda)$ & $R_1=x[x,y]$, $R_2=y[x,y]^{-1}$ & $\lambda=6$, $L=25$ & $175{,}612$ distinct signed cyclic $7{,}317$-windows \\
\bottomrule
\end{tabular}}
\end{table}

The ten named controls alongside the $574$ unimodular pairs of the project
benchmark are \texttt{basis} $=(x,y)$, $C(5)=(X^2 Y^5 x y^4,X Y^3 X^2 Y)$,
\texttt{ac-00742} $=(Y^2 X y X Y x,Y X y X Y x Y X y x)$,
$\mathrm{AK}(2)=(x^2 Y^3,x y x Y X Y)$, $\mathrm{AK}(3)=(x^3 Y^4,x y x Y X Y)$,
the seven-letter first-relator presentation
$P_1=(y X Y X y x^2,Y^2 x y X y x)$ (transcribed from
$(b A B A b a^2,B^2 a b A b a)$), Example~\ref{ex:negative}, and
$R_k=(y^k x^2 Y^k X,y^{k+1}x^2 Y^k X)$ for $k=2,3,4$ (uppercase denoting
inverses). On $P_1$ at $n=3$, the direct swap route ($34$ commutator swaps) produces
$|R|=12$, $|T|=499$, freely reduced relator lengths $|U|=30$ and $|V|=509$
($513$ before free cancellation), a $326$-move ordinary path
$(U,V,m)\ac(p,q,m)$ ($300$ elimination moves and $26$ moves reversing a
$16$-step normalization with five products), and a $279$-move ordinary
trivialization $(U,V,mX)\ac(x,y,m)$. The replay tests also rejected deleting
the last product or appending an inversion to each of the $24$ paths.
On the largest benchmark words ($\max|T|=5{,}476{,}059$), the inverse check
uses factored identities for $R$ and $T$. We also tested literal
full-word expansion on \texttt{basis}, $P_1$, $\mathrm{AK}(2)$, and
$\mathrm{AK}(3)$. None of these finite computations tests an Andrews--Curtis
trivialization of $\mathrm{AK}(3)$ or $P_1$, executes the unbounded virtual
specialness search of Proposition~\ref{prop:linear}, or substitutes for the
written proofs.

\appendix

\section{The older rank-four Fibonacci-block action}\label{app:old}

Before the all-$n\ge 3$ companion-matrix construction of
Sections~\ref{sec:construction}--\ref{sec:kernel}, an earlier route constructed
paired fillings in fixed fibre rank $n=4$ whose homology action is a direct sum
of two $2\times 2$ Fibonacci blocks rather than an irreducible companion matrix.
We record its self-contained proof and establish its exact scope, including an
explicit obstruction to word-hyperbolicity.

\begin{proposition}[Paired fillings with two Fibonacci blocks in fibre rank four]\label{prop:old-f4}
Given any unimodular presentation $P=\langle x,y\mid p,q\rangle$, one can
effectively construct a presentation $Q_{\mathrm{old}}=\langle x,y,m\mid U_{\mathrm{old}},V_{\mathrm{old}}\rangle$
such that, with $\mu=m x^{-1}$:
\begin{enumerate}
\item\label{itm:old-1} $G_{\mathrm{old}}=G(Q_{\mathrm{old}})\cong F_4\rtimes_{\phi_{\mathrm{old}}}\langle m\rangle$
is torsion-free with free fibre basis $(x,a,y,b)$, on which $(\phi_{\mathrm{old}})_*$
is $\bigl(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\bigr)\oplus\bigl(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\bigr)$
of characteristic polynomial $(t^2-t-1)^2$ and $\det(I-(\phi_{\mathrm{old}})_*)=1$.
\item\label{itm:old-2} In $F(x,y,m)$, $(U_{\mathrm{old}},V_{\mathrm{old}},m)\ac(p,q,m)$
and $(U_{\mathrm{old}},V_{\mathrm{old}},\mu)\ac(x,y,m)$ by explicit ordinary moves.
\item\label{itm:old-3} The marked group $(G_{\mathrm{old}},\mu)$ is realized by
an aspherical smooth ribbon disk exterior in $B^4$, and framed surgeries along
sections representing $m$ and $\mu$ in the corresponding $M_4$-bundle over $S^1$
yield open books $X_{\mu,\mathrm{old}}\cong_{\diff} S^4$ and
$X_{m,\mathrm{old}}\cong_{\diff}\partial W(P)$.
\item\label{itm:old-4} For any preselected integer $j\ge 2$, modifying the
construction fixes the induced action of $\phi_{\mathrm{old}}$ on
$F_4/\gamma_j F_4$ across all unimodular inputs $P$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Euclidean row reduction via ordinary moves in $F(x,y)$, bring $(p,q)$ to
freely reduced words $(r,s)$ with exponent vectors $(1,0)$ and $(0,1)$. Scanning
$r$ from left to right and recording the cumulative $x$-exponent $k_i\in\Z$
immediately preceding each signed occurrence $y^{\epsilon_i}$ ($\epsilon_i\in\{\pm 1\}$,
$\sum_{i=1}^q\epsilon_i=0$) writes
\[
r(x,y)=\left(\prod_{i=1}^q x^{k_i} y^{\epsilon_i} x^{-k_i}\right)x.
\]
Conjugating $r$ on the left by $y^k$ ($k\in\Z$) inserts $y^k$ at $x$-height $0$
and $y^{-k}$ at $x$-height $\exp_x(r)=1$, decreasing $\sum_{i=1}^q k_i\epsilon_i$
by $k$; free cancellations of adjacent $y^{\pm 1}$ cancel equal heights with
opposite signs, and cancellations of $x^{\pm 1}$ leave later heights unchanged.
Conjugating $r$ by $y^k$ for $k=\sum_{i=1}^q k_i\epsilon_i$ therefore achieves
$\sum_{i=1}^q k_i\epsilon_i=0$.

On three free letters $A,B,C$, define words $H_i(A,B,C)$ ($i\in\Z$) recursively by
\begin{equation}\label{eq:old-H}
\begin{gathered}
H_0=B,\\
H_{i+1}=A H_i B^{-1} C A^{-1}\quad(i\ge 0),\qquad
H_{i-1}=A^{-1} H_i A C^{-1} B\quad(i\le 0).
\end{gathered}
\end{equation}
By induction on $|i|$, $[H_i]_{\ab}=[B]+i([C]-[B])$, while
$H_i(A,B,B)=A^i B A^{-i}$ and $H_i(A,B,A^{-1}B A)=B$ for all $i\in\Z$. Putting
$W(A,B,C)=\bigl(\prod_{i=1}^q H_{k_i}(A,B,C)^{\epsilon_i}\bigr)A$, the
conditions $\sum\epsilon_i=0$ and $\sum k_i\epsilon_i=0$ give $[W]_{\ab}=[A]$,
$W(A,B,B)=r(A,B)$, and $W(A,B,A^{-1}B A)=A$ (since $B^{\sum\epsilon_i}=1$).

On the free basis $(x,a,y,b)$ of $F_4$, define $\phi_{\mathrm{old}}$ by
\[
\begin{aligned}
\phi_{\mathrm{old}}(x)&=a,&
\phi_{\mathrm{old}}(a)&=x\,W(a,b,y),\\
\phi_{\mathrm{old}}(y)&=b,&
\phi_{\mathrm{old}}(b)&=y\,s(a,b).
\end{aligned}
\]
Its explicit two-sided inverse $\psi_{\mathrm{old}}$ sends $a\mapsto x$,
$b\mapsto y$, then $y\mapsto Y:=b\,s(x,y)^{-1}$, and finally
$x\mapsto a\,W(x,y,Y)^{-1}$ (substituting the already-recovered $Y$ into the
third slot of $W$). On $H_1(F_4;\Z)$, $[W(a,b,y)]=[a]$ and $[s(a,b)]=[b]$,
giving the two diagonal blocks $\bigl(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\bigr)$
of~\eqref{itm:old-1}. Eliminating $a=x_1=m x m^{-1}$ and $b=y_1=m y m^{-1}$ in
$F_4\rtimes_{\phi_{\mathrm{old}}}\langle m\rangle$ leaves
\[
U_{\mathrm{old}}=x^{-1} x_2\,W(x_1,y_1,y)^{-1},\qquad
V_{\mathrm{old}}=y^{-1} y_2\,s(x_1,y_1)^{-1}.
\]
At $m=1$, $(U_{\mathrm{old}},V_{\mathrm{old}})$ specializes to $(r^{-1},s^{-1})\ac(p,q)$.
At $m=x$, we have $x_1=x_2=x$, $y_1=x y x^{-1}$, $y_2=x^2 y x^{-2}$, and
$y=x_1^{-1}y_1 x_1$, so $W(x_1,y_1,y)=W(x,y_1,x^{-1}y_1 x)=x$ and
$U_{\mathrm{old}}|_{m=x}=x^{-1}x\cdot x^{-1}=x^{-1}$; inverting row $1$ to $x$
and erasing $x$ from row $2$ reduces $V_{\mathrm{old}}|_{m=x}$ to
$y^{-1}y\,s(1,y)^{-1}=y^{-1}$ (since $[s]_{\ab}=(0,1)$), giving~\eqref{itm:old-2}.
Both specializations are two-row paths, so retaining $m$ or $\mu$ gives
the asserted triples by Lemma~\ref{lem:donor}. Adjoin $a=x_1$ and $b=y_1$
and substitute in the two remaining rows as in Lemma~\ref{lem:aspherical},
recovering the aspherical rose mapping torus up to homotopy. The $m=x$
path lifts to the unfilled pair as in Proposition~\ref{prop:ribbon-disk}.
In Proposition~\ref{prop:geom} use the four fibre letters $x,a,y,b$, the
graph section for $a^{-1}m$, and the two defining pairs for $a,b$. The
augmented matrix is unimodular since $\det(I-(\phi_{\mathrm{old}})_*)=1$.
The same surgeries and slides therefore give~\eqref{itm:old-3}.

For~\eqref{itm:old-4}, given $j\ge 2$, normalize $(r,s)\equiv(x,y)\pmod{\gamma_{j+1}F_2}$
by adapting Lemma~\ref{lem:lcs-norm}\eqref{itm:norm-lcs} to the basis $(x,y)$,
and express $A^{-1}r(A,B)\in\gamma_{j+1}F(A,B)$ as a product of conjugates of
signed left-normed weight-$(j+1)$ commutators in $\{A,B\}$. These normally
generate by induction. Killing these commutators makes the
previous weight central, and hence makes its whole normal closure central.
Enumerate witnesses as in Lemma~\ref{lem:donor}. Omit trivial brackets and
write each innermost mixed bracket, with either order and either sign of the
letters, as a conjugate of $E^{\pm 1}$, where $E=A^{-1}B A B^{-1}$.
Replacing that innermost $E$ by
$\widetilde{E}=E(C B^{-1})^{-1}=A^{-1}B A C^{-1}$ lowers the lower-central
weight in $F(A,B,C)$ by at most $1$ (landing in $\gamma_j F(A,B,C)\subseteq F(A,B,C)'$),
recovers $E$ at $C=B$, and collapses to $1$ at $C=A^{-1}B A$. Prefixing the
modified product by $A$ produces $W(A,B,C)\equiv A\pmod{\gamma_j F(A,B,C)}$
with both required specializations.
\end{proof}

\begin{remark}[Failure of hyperbolicity and non-reciprocity in the older rank-four action]\label{rem:old-nonhyp}
Proposition~\ref{prop:old-f4} gives no uniform guarantee of word-hyperbolicity
or full irreducibility. For example, take the trivial basis
input $P=\langle x,y\mid x,y\rangle$, one has $r=x$ (zero $y$-letters) and
$s=y$, so $W(A,B,C)=A$ and $\phi_{\mathrm{old}}$ splits over the proper free
factors $F(x,a)*F(y,b)$ via $x\mapsto a$, $a\mapsto x a$, $y\mapsto b$,
$b\mapsto y b$. In particular,
$\phi_{\mathrm{old}}([x,a])=a(x a)a^{-1}(a^{-1}x^{-1})=[a,x]=[x,a]^{-1}$, so
$\phi_{\mathrm{old}}^2([x,a])=[x,a]$ and $\langle[x,a],m^2\rangle\cong\Z^2\le G_{\mathrm{old}}$.
Independence follows by height projection and infinite order of the
commutator in the fibre. Thus this example is not word-hyperbolic. The
uniform arguments of Section~\ref{sec:hyperbolic} and the conjugate-width
argument in Corollary~\ref{cor:conditional} need other input here.
Non-reciprocity of $(t^2-t-1)^2$ excludes an \emph{orientation-preserving}
homeomorphism of a compact orientable surface with one boundary component
for either section, since its homology action would be symplectic. This
excludes the fibre monodromies of knots in $S^3$ used
in~\cite[Definition~2.2]{CK2024}. The qualification about orientation
matters. On the basis input the product $[x,a][y,b]$ maps to a conjugate
of its inverse.
\end{remark}

\section{Two small-cancellation rows with variable fibre rank}\label{app:pieces}

A third variant enforces an arbitrarily strong metric small-cancellation bound
directly on the cyclically reduced three-generator presentation, at the expense
of letting the free fibre rank grow with the input.

\begin{proposition}[Variable-rank $C'(1/\lambda)$ paired fillings]\label{prop:pieces}
Fix an integer $\lambda\ge 6$. From any unimodular $P=\langle x,y\mid p,q\rangle$,
one can effectively construct a presentation $Q_\lambda=\langle x,y,m\mid A_1,A_2\rangle$
such that, with $\mu=m x^{-1}$:
\begin{enumerate}
\item\label{itm:sc-1} The relators $A_1,A_2$ are cyclically reduced and satisfy
the metric small-cancellation condition $C'(1/\lambda)$ in $F(x,y,m)$.
\item\label{itm:sc-2} The group $G(Q_\lambda)$ is a torsion-free word-hyperbolic
free-by-cyclic group $F_R\rtimes\langle m\rangle$ of variable fibre rank
$R=2(22L+3N)$ (depending on $P$ and $\lambda$), admitting an effective faithful
representation into $\SL_d(\Z)$ and an aspherical smooth ribbon disk exterior in
$B^4$ marked by $(G(Q_\lambda),\mu)$.
\item\label{itm:sc-3} In $F(x,y,m)$, $(A_1,A_2,m)\ac(p,q,m)$ and
$(A_1,A_2,\mu)\ac(x,y,m)$ by explicit ordinary moves.
\end{enumerate}
\end{proposition}

\begin{proof}
Normalize $(p,q)\ac(r_1,r_2)$ in $F(x,y)$ to exponent rows $(1,0)$ and $(0,1)$,
and set $z_1=x$, $z_2=y$. Factor each $z_i r_i^{-1}\in F(x,y)'$ into conjugates
of $[x,y]^{\pm 1}$, replace each displayed $[x,y]$ by $[m,y]$, multiply on the
right by $r_i$, and freely reduce in $F(x,y,m)$ to obtain $W_i$ ($i=1,2$). Then
$W_i$ has total $m$-exponent zero, uses only $m$-heights $0$ and $1$ for its
non-$m$ letters, contains at least one non-$m$ letter (since
$[W_i|_{m=1}]_{\ab}=[r_i]_{\ab}\ne(0,0)$), and satisfies $W_i|_{m=1}=r_i$ and
$W_i|_{m=x}=z_i$.

Put $N=4\lambda\ge 24$, choose an integer $L>\max(N,|W_1|,|W_2|)$, and for
$1\le k\le N$ set $a_k=10L+k$ and $p_k=6L+k$. Define
\begin{equation}\label{eq:sc-rows}
\begin{gathered}
g_{ik}=z_i m^{-p_k} x^{2p_k} m^{-p_k} z_i^{-1},\qquad
B_{ik}=[m^{a_k},g_{ik}],\\
A_i=\operatorname{red}\Bigl(m^{2L} W_i m^{-2L}\prod_{k=1}^N B_{ik}\Bigr)
\end{gathered}
\end{equation}
for $i=1,2$. At $m=1$ every $B_{ik}$ vanishes and $A_i|_{m=1}=r_i$; at $m=x$
every $g_{ik}$ vanishes and $A_i|_{m=x}=x^{2L}z_i x^{-2L}\ac z_i$, giving~\eqref{itm:sc-3}
by Lemma~\ref{lem:donor}.

In the height rewriting $v_h=m^h v m^{-h}$ ($v\in\{x,y\}$), the initial factor
$m^{2L}W_i m^{-2L}$ uses only heights $2L$ and $2L+1$, while the six fibre runs
of $B_{ik}=m^{a_k}z_i m^{-p_k}x^{2p_k}m^{-p_k}z_i^{-1}m^{-a_k}z_i m^{p_k}x^{-2p_k}m^{p_k}z_i^{-1}$
lie successively at heights $a_k=10L+k$, $4L$, $-2L-k$, $-2p_k=-12L-2k$,
$-6L-k$, and $0$. Hence the global maximum height $s_+=10L+N$ and global
minimum height $s_-=-12L-2N$ in $A_i$ each occur uniquely once, both with the
positive letter $z_i$ in $B_{iN}$. Thus $A_1=1$ and $A_2=1$ express the top pair
$(x_{s_+},y_{s_+})$ as interior words times $(x_{s_-}^{-1},y_{s_-}^{-1})$ times
interior words, and symmetrically solve for $(x_{s_-},y_{s_-})$ from the
remaining levels. Shifting the window $\{s_-,\ldots,s_+-1\}$ by one unit
therefore defines an automorphism of the free group of rank
$R=2(s_+-s_-)=2(22L+3N)$. Indeed the interior letters are shifted
bijectively from all but the last level, and each new top word contains
its own bottom letter once and no other bottom letter. For the presentation
complex, adjoin the other levels in the window with defining shift cells
$mv_hm^{-1}=v_{h+1}$, working outwards from level zero. Substitute the
levels in $A_i$, writing $v_{s_+}=mv_{s_+-1}m^{-1}$. These substitutions
are slides over the defining cells. Cyclic permutation and inversion of
each $A_i$ now give the two missing top equations. This identifies
$K_{Q_\lambda}$ up to homotopy with the aspherical rose mapping torus
as in Lemma~\ref{lem:aspherical}.

To verify $C'(1/\lambda)$, note that adjacent letters in $B_{ik}$ and across
$B_{ik}B_{i,k+1}$ never cancel, so $|B_{ik}|=2a_k+8p_k+4=68L+10k+4<78L+4$.
Write $W_i=m^{r_+} C m^{r_-}$ with $C$ beginning and ending in
non-$m$ letters. As $|W_i|<L$, both $|r_\pm|<L$. After merging the final
power with $m^{a_1}$ we have a prefix $m^{2L+r_+} C$ of length
$\le 2L+|W_i|<3L$ beginning with $m$, followed by the shortened first
block starting with $m^{a_1-2L+r_-}$ ($a_1-2L+r_->7L>0$). Since $A_i$ ends
with $z_i^{-1}\ne m^{-1}$, $A_i$ is cyclically reduced. For each $1\le k\le N$
(including $k=1$), the subword
$M_{ik}=m^{-p_k}x^{2p_k}m^{-p_k}z_i^{-1}m^{-a_k}z_i$ occurs in $B_{ik}$ and
nowhere else across the four cyclic words $\{A_1,A_2,A_1^{-1},A_2^{-1}\}$: the
positive run $x^{2p_k}$ (length $\ge 12L+2>|W_j|$, separated from $z_1=x$ by
$m^{-p_k}$) identifies $k$, the next letter $z_i^{-1}$ identifies $i$, and in
$B_{ik}^{-1}$ the corresponding segment $m^{-p_k}x^{2p_k}m^{-p_k}z_i^{-1}$ is
followed by $m^{+a_k}$ rather than $m^{-a_k}$. The inverse markers $M_{ik}^{-1}$
are likewise unique. This excludes proper powers and prevents any piece from
containing a complete block (including the shortened first block). Any piece
therefore meets at most two adjacent partial blocks and the initial segment
(of length $<3L$), giving piece length $<2(78L+3)+3L=159L+6<165L$ (as $L>24$),
whereas $|A_i|>(N-1)68L=(4\lambda-1)68L>165\lambda L$ for $\lambda\ge 6$. Thus
$Q_\lambda$ satisfies $C'(1/\lambda)$, has a linear Dehn function by
Greendlinger's lemma~\cite[Chapter~V, Theorem~4.4]{LS1977}, and is
word-hyperbolic~\cite[Chapter~III.H, Theorem~2.9]{BrH1999}. Propositions~\ref{prop:linear}
and~\ref{prop:ribbon-disk} now apply using hyperbolicity of this free-by-cyclic
group, asphericity of its presentation complex and the two-row path at $m=x$. Combining a prescribed
three-generator $C'(1/\lambda)$ bound with fixed fibre rank independent of $P$ is outside this
construction.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}